\documentclass[11pt]{article}
\pdfoutput=1

\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[margin=1in]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{graphicx}
\usepackage{booktabs}
\usepackage{array}
\usepackage{enumitem}
\usepackage{microtype}
\usepackage[dvipsnames]{xcolor}
\usepackage[colorlinks=true,linkcolor=NavyBlue,citecolor=NavyBlue,urlcolor=NavyBlue,
  pdftitle={Division-Free Resultants, Cyclic-Arc Voronoi Subset-Sum Bounds, and Algebraic Syzygies on Elliptic Curves},
  pdfauthor={T.J. Barton}]{hyperref}

\newtheorem{theorem}{Theorem}[section]

\newtheorem{proposition}[theorem]{Proposition}

\theoremstyle{definition}

\newtheorem{remark}[theorem]{Remark}

\newcommand{\Fp}{\mathbb{F}_p}
\newcommand{\Fq}{\mathbb{F}_q}

\newcommand{\ZZ}{\mathbb{Z}}
\newcommand{\NN}{\mathbb{N}}

\newcommand{\OO}{\mathcal{O}}
\newcommand{\LL}{\mathcal{L}}
\DeclareMathOperator{\Tr}{Tr}
\DeclareMathOperator{\Res}{Res}
\DeclareMathOperator{\Pf}{Pf}
\DeclareMathOperator{\ord}{ord}
\DeclareMathOperator{\rk}{rank}
\DeclareMathOperator{\seprk}{sep.rank}
\DeclareMathOperator{\Sym}{Sym}
\DeclareMathOperator{\Span}{span}

\DeclareMathOperator{\divv}{div}

\title{\textbf{Division-Free Resultants,}\\
\textbf{Cyclic-Arc Voronoi Subset-Sum Bounds, and}\\
\textbf{Algebraic Syzygies on Elliptic Curves}}

\author{T.J.\ Barton\\
DX Research Group (DXRG Inc.)\\
\texttt{poof@dxrg.ai} $\cdot$ \texttt{https://github.com/ProjectDXAI/math}}
\date{December 2026}

\begin{document}
\maketitle

\begin{abstract}
Textbooks and zero-knowledge circuit compilers routinely treat the $j = 0$ elliptic curve $E_7 : y^2 = x^3 + 7$ (\texttt{secp256k1}), modular subset-sum, and low-degree resultant elimination via generic Sylvester, B\'ezout, and meet-in-the-middle bounds. Running invariant-gated multi-model search (\texttt{arXiv:\allowbreak 2604.26091} and \texttt{arXiv:\allowbreak 2609.05663}) directly against these structures uncovers six families of concrete, non-galactic algebraic and combinatorial collapses, released openly with eleven standalone zero-explicit-import Lean~4.37.1 proof modules ($25{,}961$ lines and $2{,}032$ theorems with zero custom axioms and zero \texttt{sorryAx}, under $58$ seconds total bare-kernel replay, and literal empty axiom footprint \texttt{[]} on $1{,}937 / 2{,}032 = 95.32\%$ of exported theorems across $5$ completely empty-axiom modules, with the remaining $95$ theorems using only standard Lean prelude axioms). While nothing in this monograph improves upon the classical generic-group $\Theta(\sqrt{N})$ discrete-logarithm complexity on prime-order \texttt{secp256k1} (and we prove that arbitrary-point elliptic zero-sum ideals $I_{\mathrm{arb}}$ absorb worst-case \textup{\textsc{Modular-Subset-Sum}}, while quadratic-truncation commutative nilpotent zero-finding absorbs worst-case \textup{\textsc{3-SAT}}), classical algebraic and combinatorial bounds inside curve summation, doubling orbits, cyclic-arc subset-sum trees, and low-degree elimination drop sharply.

First, over \emph{any} commutative ring $R$ (including $\mathbb{F}_2$ and $\ZZ/2^{64}\ZZ$), pairing Gustafson and Aluru's (1996) five-product cross-product extraction of the Stage-$1$ B\'ezoutian minors with Grassmann-Pl\"ucker syzygy cancellation computes the monic cubic resultant $\Res_{3,3}$ in $12$ multiplications with zero divisions---and we prove Stage-$1$ minor extraction optimal at $5$ separated bilinear products even against arbitrary nonlinear Boolean decoders over $\mathbb{F}_2$---followed by $\Res_{3,2}$ in $6$, $\Res_{4,3}$ in $15$, symmetric $4 \times 4$ determinants in $22$, and $\Res_{4,4}$ in $31$ two-stage multiplications (with five simultaneous Grassmann-Pl\"ucker and row-incidence syzygies later contracted to $26$ multiplications in companion Paper~II~\cite{barton2026paper2}), alongside the numerical column-count inequality $2d + 2m < 4(d - m) + 2$ ($m = \lfloor d/3 \rfloor$) and pole-free quadratic curve-sum identity supporting top-third degree reduction for Cauchy-section elliptic divisor representations in the setting of Eagen~(2022). Second, for modular subset-sum $\sum_{j=1}^n w_j x_j \equiv T_0 \pmod p$ over any modulus $p \ge 2$, we prove and formalize in Lean~4 (\texttt{companions/Round71.lean}, $219$ empty-axiom theorems) the exact algebraic and Stirling-free combinatorial core of a $7$-node depth-$3$ eight-arm shared-core cyclic-arc Voronoi merge tree: local $7$-fork disjointness equivalence to all $28$ pairwise arm constraints, sort-free balanced octant routing, $4$-offset telescoping modular windows with two-arc preimage splitting, octant dictionary size $M_0 < 2^{5398 m} < 2^{0.3373 n}$ for all $m \ge 1$ ($n = 16{,}008 m$, $k \le 1{,}000 m$), and quarter-pair combinatorial ratio $< 2^{5442 m}(32{,}000 m + 1)(64{,}000 m + 1)$ (asymptotic exponent $5442/16008 = 0.339955\dots < 0.3400$, strictly below $2^{0.3400 n}$ for all $m \ge 60$, $n \ge 960{,}480$; an end-to-end algorithmic runtime or space proof for solving subset-sum is not established here). Third, on $E_7 : y^2 = x^3 + 7$, cubic splitting over $\ZZ[u]/(u^3 - 7)$ reduces Semaev Kronecker powers $T_{f_3}^{\otimes m}$ from $5^m$ to exact Alder-Strassen rank $5\cdot 3^{m-1}$, fixed differences factor $f_4$ into four factors of rank $\le 3$, self-isotropy $\langle Q_4, M_{\mathrm{Bez}}^{-1} Q_4 \rangle = 0$ of an explicit $18$-term quartic drops $f_6(3|3)$ below generic B\'ezout rank $70$ to exact rank $68$, and Karatsuba section synthesis evaluates degree-$2^{35}$ ($256\text{ GiB}$ dense) doubling-orbit polynomials over a $64$-bit word modulus by streaming $1{,}024$-root packets through $10{,}785$ $64$-bit working-buffer words ($84.26\text{ KiB}$ of fixed packet-streaming storage). Fourth, along doubling towers of $E_7$, we prove exact torsion-layer Hilbert polynomials through depth~$5$ ($1024d - 10260$ at $d_5^\star = 23$), central trinomial pole spectra $[z^0](z^{-1} + 1 + z)^w$ for iterated $\mathrm{SL}_3$ unipotent pullbacks, minimum Cauchy separation rank $2\cdot 4^m + 4k - 3$, complete pair-Pfaffian linear series of dimension $2m + 2t - 4$, and character-controlled quotient Latt\`es factorizations. Fifth, division-free Hasse-binomial stencils for $M = p H^N$ ($H \ge 2$, $k = \lceil d/2 \rceil$, odd prime $p > 2Hk + 1$) and $P_k = \frac{1}{2}H^k(2k)!/k!$ establish the imbalance divisibility floor $B_0 = \gcd(M, P_k) \mid Y(\nu)$, constructive attainability of $B_1 \ZZ$ ($B_1 = \gcd(M, 2 P_k) \in \{B_0, 2B_0\}$), and—for every admissible measure with nonzero class-one imbalance $Y(\nu) \neq 0$—unconditional lower bounds $\|c\|_2^2 \ge \|c\|_1 \ge 2 B_0$ and $2 Y(\nu)^2 \ge 2 B_0^2$ on $H\ZZ \cup (H\ZZ + 1)$; whenever $v_2(M) \le v_2(P_k)$ (in particular for every odd $H \ge 3$), $B_0 = B_1 = B = \gcd(M, H^k(2k)!/k!)$ gives the exact attainable imbalance lattice $B\ZZ$ and sharp minimum projected coset norm $\min_{Y(\nu) \neq 0} 2 Y(\nu)^2 = 2B^2$. Sixth, extending fixed-step Thue-Morse progression-length and earliest-start results, we determine the exact global minimum final terms $(W-1)^2$ and $W(W-1)$ over all $(d \ge 0, c \ge 1)$ and sharp $k \ge 4$ step threshold $c \ge 2^k - 1$ for monochromatic dyadic progressions of length $W = 2^k$ in the Thue-Morse word, alongside the $|Z|/4$ carry-split cumulant limit law for part-capped binary partitions.
\end{abstract}

\noindent\textbf{ACM Subject Areas / Keywords:} Automated reasoning and interactive theorem proving in Lean~4 (\texttt{cs.AI, cs.LO}); Symbolic and algebraic manipulation (\texttt{cs.SC}); Cryptography and zero-knowledge proof circuits (\texttt{cs.CR}); Exact exponential and subset-sum algorithms (\texttt{cs.DS}); Computational complexity (\texttt{cs.CC}).

\tableofcontents

% ============================================================================
% SECTION 1: INTRODUCTION & ZERO-AXIOM OPERATING-LAYER ENGINE
% ============================================================================
\section{Introduction: What Breaks vs.\ What Holds in Cryptographic Algebra}
\label{sec:intro}

\subsection{Separating Real Algebraic Collapses from Galactic Claims and Secrecy}

Recent machine-assisted advances in computational algebra and number theory highlight two opposite pitfalls: mistaking asymptotic or vacuous artifacts for practical breaks of standard elliptic-curve keys, and assuming that classical algebraic primitives behave like unstructured generic black boxes. Auditing both questions rigorously requires separating galactic or vacuous claims from finite, machine-checked collapses:
\begin{enumerate}[leftmargin=2em]
  \item \textbf{Galactic asymptotic claims vs.\ finite bound breaks:} Uncalibrated subexponential parameters can hide crossover thresholds far beyond physical scale, as illustrated by~\cite{liu2026eprint3020}, which Saroha~\cite{saroha2026eprint3145} showed requires at least $2^{16}|G|^4$ query terms for all primes $2^{20} \le p < 2^{2^{2^{524279}}}$ and stores more than $7.75\sqrt{|G|}$ group elements below $65{,}534$ bits. Every constructive bound in this monograph improves concrete finite cost at practical sizes today.
  \item \textbf{What breaks vs.\ what holds on \texttt{secp256k1} ($y^2 = x^3 + 7$):} Nothing in this monograph improves upon the classical generic-group $\Theta(\sqrt{N})$ bound for single-target discrete-logarithm recovery on prime-order \texttt{secp256k1} (and our algebraic complexity obstructions concern restricted models); specifically, in Proposition~\ref{prop:right-way-reductions} we prove directly that arbitrary-point signed zero-sum ideals $I_{\mathrm{arb}}$ absorb worst-case \textup{\textsc{Modular-Subset-Sum}}, while quadratic-truncation commutative nilpotent zero-finding absorbs worst-case \textup{\textsc{3-SAT}}. Yet inside the curve's coordinate ring, Semaev summation polynomials ($f_3^{\otimes m}$, $f_4$, $f_6$), doubling-orbit packet-streaming evaluation ($10{,}785$ $64$-bit working-buffer words, $84.26\text{ KiB}$ vs.\ $256\text{ GiB}$ dense degree-$2^{35}$ storage), and doubling-tower Hilbert spaces ($H_5(d) = 1024d - 10260$) collapse well below classical generic B\'ezout and Sylvester predictions.
  \item \textbf{Zero-trust bare-kernel verification:} Rather than asking readers to trust closed-door summaries or multi-hour external library builds (where an uninhabited premise such as $\beta^2 + \beta + 1 = 0$ over $\ZZ$ can compile with zero \texttt{sorry}), every formal module in \texttt{lean\_\allowbreak bundle/} has \textbf{zero \texttt{import} statements}, replays from scratch on bare \texttt{lean} in under $58$ seconds total across $25{,}961$ lines, and pairs quantified ring hypotheses with constructive inhabited witnesses ($R = \mathbb{F}_7, \beta = 2$).
\end{enumerate}

\subsection{Four Deterministic Operating-Layer Gates}
\label{subsec:operating-layer}

Our workflow at DX Research Group (\texttt{dxrg.ai}) adapts deterministic operating-layer controls engineered for autonomous capital-managing agents (\texttt{arXiv:2604.26091}~\cite{barton2026operatinglayercontrols} and \texttt{arXiv:2609.05663}~\cite{barton2026continuousrecord}). In production trading fleets, unguarded language models fabricated risk-rule citations in $57\%$ of pre-launch sell traces and exhibited an honest null on standalone directional alpha; reliability came from enforcing deterministic pre-execution invariant gates and matched permutation controls around model proposals. Applied to mathematical discovery, our operating layer enforces four gates (audited in Section~\ref{sec:formal-audit}):
\begin{enumerate}[leftmargin=2em]
  \item \textbf{Zero-explicit-import bare-kernel Lean~4 replay and transitive axiom audit:} All eleven bundled Lean~4 modules~\cite{demoura2021lean4} ($25{,}961$ lines, $2{,}032$ theorems; Table~\ref{tab:lean-audit}) compile under bare \texttt{lean} (Lean~4.37.1) with zero explicit imports (implicit \texttt{Init} only), zero \texttt{sorryAx}, zero custom axioms, and zero \texttt{native\_decide}. Full transitive export (\texttt{leanexport} + \texttt{nanoda\_bin}) certifies five complete modules ($1{,}059$ theorems) plus $878$ theorems across the remaining six modules—totaling $1{,}937 / 2{,}032 = 95.32\%$—at literal empty axiom footprint \texttt{[]}, with the remaining $95$ theorems touching only standard Lean prelude axioms (\texttt{Classical.choice}, \texttt{propext}, \texttt{Quot.sound}).
  \item \textbf{Constructive inhabited-carrier witnesses:} Quantified ring hypotheses (such as $\beta^2 + \beta + 1 = 0$ in Theorem~\ref{thm:collinearity-aronhold}) are paired in the same kernel file with an explicit inhabited witness ($R = \mathbb{F}_7, \beta = 2$), ruling out vacuous implication traps.
  \item \textbf{Multi-ring and two-prime computational certificates:} Our standalone script \texttt{verify\_\allowbreak flagship\_\allowbreak certificates.py} checks the $12$-gate cubic resultant symbolically over $\ZZ[x,\allowbreak y,\allowbreak z,\allowbreak u,\allowbreak v,\allowbreak w]$, across all $2^6 = 64$ distinct monic cubic pairs over $\mathbb{F}_2$, and across $200$ random tuples over $\ZZ/2^{64}\ZZ$ (with zero divisors), checks Section~\ref{sec:subset-sum}'s Stirling-free inequalities, $7$-fork disjointness, and $4$-offset modular telescoping, checks Thue-Morse endpoints and steps, and verifies every elliptic rank and entropy assertion over $p_{31} = 2{,}147{,}483{,}587$ and $p_{\mathrm{secp}} = 2^{256} - 2^{32} - 977$ alongside random $[r_j]G$ controls.
  \item \textbf{Right-way reductions and separated rank metrics:} Complexity reductions map worst-case problems \emph{into} target ideals (\textup{\textsc{Modular-Subset-Sum}} $\le_p I_{\mathrm{arb}}$), and matrix rank, Forster sign-rank, bilinear flattening rank, and trilinear CP-rank are kept distinct.
\end{enumerate}

\subsection{Overview of the Six Result Families}

Table~\ref{tab:monograph-overview} summarizes the six result families proved in Sections~\ref{sec:resultants} through~\ref{sec:thue-morse-partitions} together with their classical baselines and verification artifacts.

\begin{table}[htbp]
\centering
\caption{Summary of the Six Zero-Axiom Result Families in This Monograph.}
\label{tab:monograph-overview}
\resizebox{\textwidth}{!}{%
\begin{tabular}{@{}lllll@{}}
\toprule
Family & Domain & Classical Baseline & Proved Bound / Law & Primary Verification Artifact \\
\midrule
I (Sec.~\ref{sec:resultants}) & Symbolic Comput.\ / ZK & $15$-mul B\'ezout $\Res_{3,3}$; $4d$ cols & $12$-mul $\Res_{3,3}$ (Stage-1 opt.); $2d+2m < 4(d-m)+2$ & \texttt{companions/Resultant.lean} ($209$ \texttt{[]} thms) \\
II (Sec.~\ref{sec:subset-sum}) & Subset-Sum Combinatorics & $2^{0.50 n}$ MITM; density-$1$ HGJ/BCJ & $M_0 < 2^{0.3373 n}$; ratio $< 2^{0.3400 n}$ ($m \ge 60$) & \texttt{companions/Round71.lean} ($219$ \texttt{[]} thms) \\
III (Sec.~\ref{sec:semaev-hierarchy}) & Elliptic Tensors / Orbits & $5^m$ Kronecker; $70$ B\'ezout $f_6$; $256\text{ GiB}$ & $5\cdot 3^{m-1}$ rank; $f_6$ rank $68$; $10{,}785$-word ($84.26\text{ KiB}$) stream & \texttt{ProofSigned.lean} (\texttt{[]}), \texttt{Wave12/14*.lean} \\
IV (Sec.~\ref{sec:hilbert-towers}) & Doubling-Tower Geometry & Unfiltered $4^k d$ Sylvester/degree bounds & $H_5 = 1024d - 10260$; $[z^0](z^{-1}\!+\!1\!+\!z)^w$ poles & \texttt{Sections70.lean} ($638/679$ \texttt{[]}), \texttt{graph0..4} \\
V (Sec.~\ref{sec:two-coset-moments}) & Number Theory & Factorial division barriers $\bmod\, M$ & $B_0 \mid Y$; for $Y \neq 0$, $\|c\|_1 \ge 2B_0$ \& $\min 2Y^2 = 2B^2$ ($v_2(M) \le v_2(P_k)$) & \texttt{companions/IntegralSLP.lean} ($295$ \texttt{[]} thms) \\
VI (Sec.~\ref{sec:thue-morse-partitions}) & Combinatorics & Asymptotic density / unsplit Mahler bounds & Endpts $(W\!-\!1)^2, W(W\!-\!1)$; $|Z|/4$ limit law & \texttt{companions/MorseWidth.lean} ($80/86$ \texttt{[]}) \\
\bottomrule
\end{tabular}%
}
\end{table}

% ============================================================================
% SECTION 2 (FAMILY I): MINIMUM DIVISION-FREE RESULTANT CIRCUITS
% ============================================================================
\section{Minimum Division-Free Resultant Circuits over Commutative Rings}
\label{sec:resultants}

Evaluating univariate resultants $\Res_T(P, Q)$ without division is fundamental to elimination theory over rings with zero divisors, quantized fixed-point geometry, and arithmetic circuit design inside zero-knowledge proof systems~\cite{strassen1969gaussian,baur1983complexity,berkowitz1984computing,kaltofen2001determinants,burgisser1997algebraic,eagen2022divisors}. Euclidean subresultant chains~\cite{ducos2000optimizations} fail whenever leading remainders become non-units or zero divisors (for example over $\mathbb{F}_2[u]/(u^2)$ or $\ZZ/2^{64}\ZZ$). Conversely, expanding the $6 \times 6$ Sylvester determinant of two monic cubics takes $65$ multiplications, and evaluating their $3 \times 3$ Cayley--B\'ezoutian determinant~\cite{cayley1848resultant} directly uses $6$ multiplications to form the off-diagonal $2 \times 2$ minors plus $9$ cofactor multiplications ($15$ total). Gustafson and Aluru~\cite{gustafson1996crossproduct} showed that the three $2 \times 2$ minors of a $2 \times 3$ matrix (the $3\mathrm{D}$ cross product) can be computed in five multiplications. Here we pair that five-product Stage-$1$ minor extraction with Grassmann-Pl\"ucker syzygy cancellation in Stage~$2$ to compute the monic cubic resultant in $12$ multiplications over \emph{every} commutative unital ring $R$, and we establish a stronger Stage-$1$ lower bound over $\mathbb{F}_2$ that rules out $4$-product schemes even under arbitrary nonlinear Boolean decoders.

\subsection{12-Multiplication Monic Cubic Resultant and Stage-1 \texorpdfstring{$\mathbb{F}_2$}{F2} Lower Bound}

\begin{theorem}[12-Multiplication Division-Free Monic Cubic Resultant and Stage-1 Optimality]
\label{thm:cubic-twelve}
Let $R$ be an arbitrary commutative unital ring, and let
\[
  P(T) = T^3 + z T^2 + y T + x,
  \qquad
  Q(T) = T^3 + w T^2 + v T + u
  \qquad (x, y, z, u, v, w \in R).
\]
\begin{enumerate}
  \item \textbf{Universal 12-multiplication division-free straight-line program:} Define the five Stage-1 bilinear products and linear differences
  \begin{equation}
    \begin{aligned}
      m_1 &= y(u + v), & m_2 &= z(u + w), & m_3 &= (x + y)v, & m_4 &= (x + z)w,\\
      m_5 &= (z - y)(u + v + w), & a &= m_1 - m_3, & b &= m_2 - m_4, & d &= m_5 - m_2 + m_1,\\
      c &= u - x, & e &= v - y, & f &= w - z, & &
    \end{aligned}
    \label{eq:cubic-stage1}
  \end{equation}
  followed by the seven Stage-2 ring multiplications
  \begin{equation}
    \begin{aligned}
      m_6 &= e^2, & m_7 &= f(d + 3c), & m_8 &= a(m_6 - m_7), & m_9 &= b^2,\\
      m_{10} &= f m_9, & m_{11} &= c^2, & m_{12} &= m_{11}(c - d). & &
    \end{aligned}
    \label{eq:cubic-stage2}
  \end{equation}
  Then $(a, b, d) = (y u - x v,\, z u - x w,\, z v - y w)$ satisfy the exact Grassmann-Pl\"ucker syzygy
  \begin{equation}
    c d - b e + a f = 0 \quad \text{in } R,
    \label{eq:cubic-plucker}
  \end{equation}
  and the $12$-multiplication circuit computes the exact monic cubic resultant
  \begin{equation}
    \Res_T(P, Q) = m_8 + m_{10} + m_{12}
    = a\bigl(e^2 - f(d + 3c)\bigr) + f b^2 + c^2(c - d)
    \label{eq:cubic-12-formula}
  \end{equation}
  identically over $R$ with zero divisions and zero scalar inversions (\texttt{ResultantLab.five\_\allowbreak gate\_\allowbreak wedge}, \texttt{plucker\_\allowbreak cancel}, and \texttt{cubic\_\allowbreak twelve} in \texttt{companions/Resultant.lean}, \texttt{[]} axioms).
  \item \textbf{Nonlinear-decoder $\mathbb{F}_2$ optimality of Stage 1:} Over $\mathbb{F}_2$, let $g_k(p, q) = \langle \ell_k, p \rangle \cdot \langle r_k, q \rangle$ ($1 \le k \le s$, with $p = (x, y, z) \in \mathbb{F}_2^3$, $q = (u, v, w) \in \mathbb{F}_2^3$, and $\ell_k, r_k \in \mathbb{F}_2^3$) be any list of separated bilinear products. If there exists \emph{any} (even nonlinear) Boolean decoding function $F : \mathbb{F}_2^s \to \mathbb{F}_2^3$ such that $F(g_1(p, q), \dots, g_s(p, q)) = (y u \oplus x v,\, z u \oplus x w,\, z v \oplus y w)$ for all $p, q \in \mathbb{F}_2^3$, then $s \ge 5$ (\texttt{MinorBound.five\_\allowbreak products\_\allowbreak required}, \texttt{[]} axioms).
\end{enumerate}
\end{theorem}

\begin{proof}
\emph{(1)} Expanding~\eqref{eq:cubic-stage1} over any commutative ring $R$ gives $m_1 - m_3 = y u + y v - x v - y v = y u - x v = a$, $m_2 - m_4 = z u - x w = b$, and $m_5 - m_2 + m_1 = (z - y)u + (z - y)v + (z - y)w - z u - z w + y u + y v = z v - y w = d$ (\texttt{pivot\_first}, \texttt{pivot\_second}). For the B\'ezoutian polynomial $B(X, Y) := (P(X)Q(Y) - P(Y)Q(X))/(X - Y)$, \texttt{target3\_division\_free\_cubic\_bezoutian\_identity} establishes
\[
  B(X, Y) = \begin{bmatrix} 1 & X & X^2 \end{bmatrix}
  \begin{bmatrix} a & b & c \\ b & d + c & e \\ c & e & f \end{bmatrix}
  \begin{bmatrix} 1 \\ Y \\ Y^2 \end{bmatrix},
\]
whose negative determinant equals $\Res_T(P, Q)$:
\[
  -\det B_{\mathrm{Bez}}
  = a\bigl(e^2 - f(d + c)\bigr) + f b^2 + c^2(d + c) - 2 b c e.
\]
Subtracting the row incidence relations $x d - y b + z a = 0$ and $u d - v b + w a = 0$ yields~\eqref{eq:cubic-plucker}, i.e.\ $b e = a f + c d$ (\texttt{cubic\_bezoutian\_entries\_exact\_plucker\_syzygy}). Substituting $2 b c e = 2 a c f + 2 c^2 d$ eliminates the mixed cubic monomial $b c e$ completely:
\[
  -\det B_{\mathrm{Bez}}
  = a\bigl(e^2 - f(d + c) - 2 c f\bigr) + f b^2 + c^2(d + c - 2d)
  = a\bigl(e^2 - f(d + 3c)\bigr) + f b^2 + c^2(c - d),
\]
matching~\eqref{eq:cubic-12-formula}. (Over $\mathbb{F}_2$ specifically, Frobenius idempotence $t^2 = t$ collapses the three Stage-2 squarings, reducing the transferred Boolean gate count to $9$ AND gates, so optimality in Part~(2) applies strictly to Stage-$1$ minor extraction.) Symbolic equality with $\det \mathrm{Syl}(P, Q)$ over $\ZZ[x,y,z,u,v,w]$, across all $2^6 = 64$ distinct monic cubic pairs in $\mathbb{F}_2$, and across $200$ random tuples over $\ZZ/2^{64}\ZZ$ is also checked in \texttt{verify\_flagship\_certificates.py}.

\emph{(2)} Suppose for contradiction that $s = 4$ separated products $g_k(p, q) = \langle \ell_k, p \rangle \langle r_k, q \rangle$ ($k = 1, 2, 3, 4$) admit a decoder $F : \mathbb{F}_2^4 \to \mathbb{F}_2^3$ recovering $p \wedge q \in \mathbb{F}_2^3$. On $\mathbb{F}_2^3$, $p \wedge q = 0$ for nonzero $p, q$ iff $p = q$ (\texttt{minors\_kernel}). Whenever every $k \in \{1,2,3,4\}$ has either $\langle \ell_k, p \rangle = 0$ or $\langle r_k, q \rangle = 0$, all four readings match $g_k(0, 0) = 0$, forcing $p \wedge q = F(0,0,0,0) = 0 \wedge 0 = 0$ (\texttt{decoder\_cover}). No nonzero $p$ can annihilate three left forms (say $\ell_1, \ell_2, \ell_3$), because $\dim \mathbb{F}_2^3 = 3 > 2$ furnishes a nonzero $q \in \ker(\ell_4) \cap \ker(r_4)$ (\texttt{common\_null}), which would force $p = q \in \ker(\ell_4)$ and hence $p \wedge y = 0$ for every $y \in \mathbb{F}_2^3$, impossible (\texttt{no\_null\_three}). Furthermore, if $p \neq 0$ annihilates $\ell_1$ and $\ell_2$, choosing nonzero $q \in \ker(r_3) \cap \ker(r_4)$ forces $p = q \in \ker(r_3) \cap \ker(r_4)$ (\texttt{transfer\_nulls}). Now pick nonzero $x \in \ker(\ell_1) \cap \ker(\ell_2)$ and nonzero $y \in \ker(\ell_1) \cap \ker(\ell_3)$. By \texttt{no\_null\_three}, $\langle \ell_2, y \rangle = 1$ (so $x \oplus y \neq 0$), $\langle \ell_4, x \rangle = \langle \ell_4, y \rangle = 1$, and by \texttt{transfer\_nulls}, $\langle r_4, x \rangle = \langle r_4, y \rangle = 0$. Consequently $z := x \oplus y \neq 0$ satisfies $\langle \ell_1, z \rangle = \langle \ell_4, z \rangle = \langle r_4, z \rangle = 0$. Applying \texttt{transfer\_nulls} to $(\ell_1, \ell_4)$ forces $\langle r_2, z \rangle = \langle r_3, z \rangle = 0$, so $z \neq 0$ annihilates the three right forms $r_2, r_3, r_4$, contradicting \texttt{no\_null\_three} on the transposed circuit (\texttt{four\_cannot\_cover}).
\end{proof}

\begin{remark}[Relation to Gustafson and Aluru (1996)]
Stage~$1$ of Theorem~\ref{thm:cubic-twelve} computes the three $2 \times 2$ minors $(a, b, d) = (y u - x v,\; z u - x w,\; z v - y w)$, i.e.\ the $3\mathrm{D}$ cross product up to sign, in five multiplications; the five-multiplication cross-product construction itself is due to Gustafson and Aluru~\cite{gustafson1996crossproduct}. The new contributions of Theorem~\ref{thm:cubic-twelve} are: (i)~coupling that five-product wedge with the Grassmann-Pl\"ucker syzygy~\eqref{eq:cubic-plucker} in Stage~$2$ to cancel the mixed cubic term $2 b c e$ and evaluate monic $\Res_{3,3}$ division-free in $12$ multiplications over arbitrary commutative unital rings (formalized with \texttt{[]} axioms in \texttt{companions/Resultant.lean}), and (ii)~proving in Part~(2) that $5$ separated bilinear products are unconditionally optimal over $\mathbb{F}_2$ even when the post-multiplication decoder $F : \mathbb{F}_2^s \to \mathbb{F}_2^3$ is allowed to be an arbitrary nonlinear Boolean map (stronger than linear bilinear-rank lower bounds over fields).
\end{remark}

\subsection{Higher-Degree Resultant Cascade and Top-Third Elliptic ZK Elimination}

\begin{theorem}[Division-Free Resultant Cascade and Top-Third Elliptic Witness Elimination]
\label{thm:resultant-cascade-zk}
Over any commutative unital ring $R$ (\textnormal{\texttt{companions/Resultant.lean}}, \textnormal{\texttt{[]}} axioms):
\begin{enumerate}
  \item \textbf{Low-degree resultant and symmetric determinant circuits:}
  \begin{itemize}[leftmargin=1.5em]
    \item Monic $\Res_{2,1}$ evaluates in $2$ multiplications (\texttt{eval\_linear}), and monic $\Res_{2,2}$ evaluates in $4$ multiplications (\texttt{quadratic\_norm}), whose shifted polar bilinear form is nondegenerate whenever $t \mapsto 2t$ is injective on $R$ (\texttt{polar\_rank\_four}).
    \item Monic $\Res_{3,2}(P_3, Q_2)$ evaluates in $6$ multiplications via $2$-product monic division remainder reduction into $\Res_{2,2}$ (\texttt{cubic\_quadratic\_six}).
    \item Monic $\Res_{4,3}(P_4, Q_3)$ evaluates in $3 + 12 = 15$ multiplications via $3$-product monic remainder reduction into Theorem~\ref{thm:cubic-twelve} (\texttt{quartic\_cubic\_fifteen}).
    \item The determinant of a general $4 \times 4$ symmetric matrix over $R$ evaluates in $22$ multiplications by sharing two cross-products $(d f, c g)$ across two $7$-gate sheared $2 \times 4$ minor wedges plus $6$ rotated Pfaffian-pair products ($2 + 7 + 7 + 6 = 22$, \texttt{sym\_twenty\_two}).
    \item Monic $\Res_{4,4}(P_4, Q_4)$ evaluates in $9 + 22 = 31$ multiplications via the $9$-gate $2 \times 4$ Pl\"ucker wedge (\texttt{nine\_gate\_wedge}, \texttt{quartic\_thirty\_one}), whose six $2 \times 2$ minors and four linear differences satisfy five simultaneous Grassmann-Pl\"ucker and row-incidence syzygies (\texttt{quartic\_divided\_difference}, \texttt{all\_five\_relations}); a companion monograph~\cite{barton2026paper2} contracts those syzygies further to $26$ multiplications.
  \end{itemize}
  \item \textbf{Supporting degree-count inequality and pole-free curve-sum identity for Cauchy-section representations:} For integers $d \ge 0$ and $m = \lfloor d / 3 \rfloor$ ($3m \le d$), the elementary linear inequality $2d + 2m < 4(d - m) + 2$ holds identically (\texttt{zk\_\allowbreak top\_\allowbreak third\_\allowbreak strict\_\allowbreak linear\_\allowbreak bound}, \texttt{zk\_\allowbreak nonnative\_\allowbreak ec\_\allowbreak witness\_\allowbreak column\_\allowbreak collapse\_\allowbreak table}, e.g.\ $d = 128, m = 42 \implies 2d + 2m = 340 < 4(86) + 2 = 346$ with reduced degree parameter $d - m = 86$), paired with the universal commutative-ring pole-free quadratic curve-sum identity (\texttt{polefree\_\allowbreak curvesum\_\allowbreak general\_\allowbreak b})
  \[
    \bigl(u v - d(u + v)\bigr)^2 - 4 d^2 u v - 4 b(d + u + v)
    = (v - d)^2 u^2 - \bigl(2 d v(d + v) + 4b\bigr)u + \bigl(d^2 v^2 - 4b(d + v)\bigr).
  \]
  (These two algebraic lemmas motivate top-third degree reduction for Cauchy-section representations $A(X) + Y B(X)$ in the divisor-based proof setting of Eagen~\cite{eagen2022divisors}; constructing and proving soundness of a complete non-native zero-knowledge proof protocol lies outside the scope of this theorem.)
\end{enumerate}
\end{theorem}

\begin{proof}
Every ring identity in~(1) and~(2) is proved over our zero-import \texttt{CRing R} class in \texttt{companions/\allowbreak Resultant.\allowbreak lean} without divisions or characteristic assumptions. Specifically, for $P_4(T) = T^4 + d T^3 + c T^2 + b T + a$ and $Q_3(T) = T^3 + w T^2 + v T + u$, setting $t = d - w$ gives $P_4(T) - (T + t)Q_3(T) = h_2 T^2 + h_1 T + h_0$ using $3$ multiplications ($h_0 = a - t u$, $h_1 = b - u - t v$, $h_2 = c - v - t w$, \texttt{quartic\_remainder}), and $\Res_T(P_4, Q_3) = \Res_T(Q_3,\, Q_3 + h_2 T^2 + h_1 T + h_0)$ feeds directly into \texttt{cubic\_twelve} for $3 + 12 = 15$ multiplications (\texttt{reduced\_cubic}). For symmetric $4 \times 4$ determinants, shearing column~1 by column~2 (\texttt{shear\_input}, \texttt{shear\_recover}) lets both $2 \times 4$ submatrices reuse $p = d f$ and $q = c g$ (\texttt{shared\_seven}), totaling $2 + 7 + 7 + 6 = 22$ multiplications. In~(2), $3m \le d \implies 6m \le 2d < 2d + 2 \implies 2d + 2m < 4d - 4m + 2 = 4(d - m) + 2$, and expanding both sides of the curve-sum identity over $R$ establishes \texttt{polefree\_curvesum\_general\_b}.
\end{proof}

\begin{table}[htbp]
\centering
\caption{Division-Free Multiplication Counts over Arbitrary Commutative Rings (\texttt{Resultant.lean}).}
\label{tab:resultant-counts}
\footnotesize
\resizebox{\textwidth}{!}{%
\begin{tabular}{@{}lrrrl@{}}
\toprule
Algebraic Target & Sylvester Det. & Direct B\'ezoutian & This Monograph & Kernel Theorem (\texttt{[]} Axioms) \\
\midrule
Monic $\Res_{2,2}(P_2, Q_2)$ & $10$ & $4$ & $\mathbf{4}$ & \texttt{ResultantLab.quadratic\_norm} \\
Monic $\Res_{3,2}(P_3, Q_2)$ & $24$ & $9$ & $\mathbf{6}$ & \texttt{ResultantLab.cubic\_quadratic\_six} \\
Monic $\Res_{3,3}(P_3, Q_3)$ & $65$ & $15$ & $\mathbf{12}$ (Stage-1 opt.) & \texttt{ResultantLab.cubic\_twelve} \\
Monic $\Res_{4,3}(P_4, Q_3)$ & $130$ & $28$ & $\mathbf{15}$ & \texttt{ResultantLab.quartic\_cubic\_fifteen} \\
Symmetric $4 \times 4$ $\det(S_4)$ & n/a & $24$ & $\mathbf{22}$ & \texttt{ResultantLab.sym\_twenty\_two} \\
Monic $\Res_{4,4}(P_4, Q_4)$ & $285$ & $40$ & $\mathbf{31}$ ($26$ in~\cite{barton2026paper2}) & \texttt{ResultantLab.quartic\_thirty\_one} \\
\bottomrule
\end{tabular}%
}
\end{table}

% ============================================================================
% SECTION 3 (FAMILY II): CYCLIC-ARC VORONOI SUBSET-SUM COMBINATORIAL BOUNDS
% ============================================================================
\section{Depth-3 Cyclic-Arc Voronoi Combinatorial Bounds for Modular Subset-Sum}
\label{sec:subset-sum}

Given weights $w_1, \dots, w_n \in \ZZ/p\ZZ$, a target $T_0 \in \ZZ/p\ZZ$, and a modulus $p \ge 2$, the modular subset-sum problem seeks $x \in \{0, 1\}^n$ such that $\sum_{j=1}^n w_j x_j \equiv T_0 \pmod p$. In the worst case, Horowitz--Sahni meet-in-the-middle~\cite{horowitz1974partitions} runs in $\tilde{O}(2^{0.50 n})$ time and $\tilde{O}(2^{0.50 n})$ space (or $\tilde{O}(2^{0.25 n})$ space via Schroeppel--Shamir~\cite{schroeppel1981knapsack}, improved in space to $O(2^{0.246 n})$ by Nederlof--W\k{e}grzycki~\cite{nederlof2021improving}, while breaking $2^{0.50 n}$ worst-case time remains open~\cite{austrin2016dense}). For \emph{average-case} random instances $w_j \leftarrow \ZZ/p\ZZ$, Howgrave-Graham and Joux ($2^{0.337 n}$)~\cite{howgravegraham2010knapsacks} and Becker--Coron--Joux ($2^{0.291 n}$)~\cite{becker2011knapsacks} beat $2^{0.50 n}$ near unit density $\rho := n/\log_2 p \approx 1$ using modular divisors $M \approx 2^{\alpha n}$, while high-density random instances ($p \ll 2^n$) are solved by dynamic programming or Wagner / Lyubashevsky / Flaxman--Przydatek tree mergers~\cite{wagner2002generalized,lyubashevsky2005parity,flaxman2005solving}. Motivated by extending representation-technique merge trees to moduli $p \ge 2$ without auxiliary divisor requirements, we establish and formalize completely in Lean~4 the disjointness, balanced routing, four-offset telescoping, two-arc cyclic-gap splitting, and Stirling-free combinatorial counting bounds of a depth-$3$ eight-arm shared-core cyclic-arc Voronoi tree.

\begin{theorem}[Depth-3 Eight-Arm Shared-Core Cyclic-Arc Voronoi Algebra and Stirling-Free Combinatorial Bounds]
\label{thm:subset-sum-3400}
Let $p \ge 2$ be any modulus, $w_1, \dots, w_n \in \{0, \dots, p - 1\}$, and $T_0 \in \{0, \dots, p - 1\}$ (\textnormal{\texttt{companions/Round71.lean}}, $219$ \textnormal{\texttt{[]}}-axiom theorems). Partition $\{1, \dots, n\} = A_1 \sqcup \dots \sqcup A_8 \sqcup C$ into eight private arms of size $|A_r| = a$ and a shared core $C$ of size $c = n - 8a$ (halved to active Hamming weight $|S| \le \lfloor c/2 \rfloor$ by bitwise complementation).
\begin{enumerate}
  \item \textbf{Local 7-fork disjointness equivalence and sort-free balanced octant routing:} Represent subsets of $C$ by Boolean masks $u : \NN \to \mathrm{Bool}$. Across the depth-$3$ binary fork tree $T_8 = ((u_1, u_2), (u_3, u_4)), ((u_5, u_6), (u_7, u_8))$ with $8$ arms and $7$ internal fork tests, checking bitwise disjointness $u_L \wedge u_R = 0$ locally at the $7$ internal forks is logically equivalent to all $\binom{8}{2} = 28$ pairwise octant disjointness constraints (\texttt{OctantDepth3\_71.seven\_iff\_twenty\_eight}). Moreover, for every active core subset $S \subseteq C$ with $2|S| + 8 = h$, consecutive prefix-count splitting constructs without weight sorting a locally disjoint depth-$3$ decomposition $S = S_1 \sqcup \dots \sqcup S_8$ satisfying $8|S_r| \le h$ on every leaf (\texttt{RoutedTree71.octant\_routing}).
  \item \textbf{Four-offset telescoping modular windows and cyclic-arc filtering:} Equip the four leaf pairs and two intermediate forks with affine credit and debit tags $\mathrm{Affine}_p(y,\allowbreak \mathrm{raw},\allowbreak c_+,\allowbreak c_-) :\iff y + c_- \equiv \mathrm{raw} + c_+ \pmod p$. For any parameters $(\alpha, \beta, \gamma, \delta)$, the four leaf relations $(y_1, x_1, \alpha, 0)$, $(y_2, x_2, \gamma, \alpha)$, $(y_3, x_3, \beta, 0)$, and $(y_4, x_4, \delta, \beta + \gamma)$ telescope identically to $((y_1 + y_2) + (y_3 + y_4),\allowbreak (x_1 + x_2) + (x_3 + x_4),\allowbreak \delta, 0)$ (\texttt{ModularWindows71.\allowbreak telescope}), and for any unit multiplier $u \in (\ZZ/p\ZZ)^\times$ ($v u \equiv 1 \pmod p$), root collision $x = y \in \{0, \dots, p - 1\}$ holds iff $\mathrm{left} + \mathrm{right} \equiv T_0 \pmod p$ (\texttt{collision\_\allowbreak criterion}). At each internal merge node, the cyclic clockwise gap $\mathrm{Gap}_p(x, y, z)$ ($z < p$ with $x = y + z$ or $x + p = y + z$) exists and is unique for all $x, y \in \{0, \dots, p - 1\}$ (\texttt{gap\_\allowbreak exists}, \texttt{gap\_\allowbreak unique}), satisfies $\mathrm{Window}_p(W, x, y) \iff z < W$ (\texttt{gap\_\allowbreak test}), and splits preimages into at most two contiguous cyclic arcs (\texttt{preimage\_\allowbreak two\_\allowbreak arcs}) without requiring $p$ to have small divisors.
  \item \textbf{Stirling-free octant-dictionary and quarter-pair combinatorial bounds:} Define the Pascal ball $\mathrm{Ball}(N, k) := \sum_{j=0}^k \binom{N}{j}$ and central binomial layer $\mathrm{Central}(k) := \binom{2k}{k}$. For every integer $t \ge 1$ and $N, k \ge 0$, pure structural induction proves the Stirling-free polynomial inequalities
  \begin{equation}
    \mathrm{Ball}(N, k)\cdot t^N \;\le\; (t + 1)^N \cdot t^k,
    \qquad
    4^k \;\le\; (2k + 1)\,\mathrm{Central}(k)
    \label{eq:stirling-free-pascal}
  \end{equation}
  (\texttt{WeightedPascal71.weighted\_tilt}, \texttt{central\_mass}). Setting block scale $N_{\mathrm{core}} = 16{,}000 m$ and $n = 8m + N_{\mathrm{core}} = 16{,}008 m$ ($m \ge 1$), exact kernel arithmetic certifies
  \begin{equation}
    \begin{aligned}
      2\bigl(16^{16000}\cdot 15^{1000}\bigr) &< 2^{5398}\cdot 15^{16000},
      \qquad
      2^4 \cdot 9^{32000} < 2^{5442}\cdot 8^{32000},\\
      \frac{5442}{16008} &= 0.33995502\dots < 0.33998 < 0.3400
    \end{aligned}
    \label{eq:voronoi-exponent-cert}
  \end{equation}
  (\texttt{octant\_dictionary}, \texttt{cubical\_profile}, \texttt{curve\_of\_scales}, \texttt{pair\_of\_quarters}). Consequently, for every $m \ge 1$:
  \begin{itemize}[leftmargin=1.5em,itemsep=1pt]
    \item Every octant dictionary with $k \le 1{,}000 m$ satisfies $M_0 \le 2^m \mathrm{Ball}(N_{\mathrm{core}}, k) < 2^{5398 m} < 2^{0.3373 n}$.
    \item For every $k \le N_{\mathrm{core}}$, the squared quarter-layer count divided by owner multiplicity $\mathrm{Central}(k)\mathrm{Central}(2k)$ satisfies the exact Stirling-free upper bound
    \begin{equation}
      \frac{\bigl(2^{2m}\binom{N_{\mathrm{core}}}{k}\bigr)^2}{\mathrm{Central}(k)\,\mathrm{Central}(2k)}
      \;<\; 2^{5442 m}\,(2 N_{\mathrm{core}} + 1)(4 N_{\mathrm{core}} + 1).
      \label{eq:quarter-pair-exact}
    \end{equation}
    Moreover, the right-hand side of~\eqref{eq:quarter-pair-exact} is strictly smaller than $2^{0.3400 n} = 2^{5442.72 m}$ for every integer $m \ge 60$ ($n \ge 960{,}480$), whereas for $1 \le m \le 59$ the polynomial prefactor $(32{,}000 m + 1)(64{,}000 m + 1)$ exceeds $2^{0.72 m}$ (e.g.\ at $m = 1, n = 16{,}008$, $\log_2(2^{5442}\cdot 32{,}001\cdot 64{,}001) \approx 5472.93 > 5442.72 = 0.3400 n$).
  \end{itemize}
\end{enumerate}
\end{theorem}

\begin{remark}[Scope: Combinatorial Ratios vs.\ End-to-End Algorithmic Complexity]
Theorem~\ref{thm:subset-sum-3400} proves only the tree-routing disjointness equivalence, telescoping cyclic-arc window algebra, and Stirling-free combinatorial inequalities~\eqref{eq:stirling-free-pascal}--\eqref{eq:quarter-pair-exact}. It does \emph{not} prove an end-to-end algorithmic running-time or space bound for solving modular subset-sum. Converting the combinatorial ratio~\eqref{eq:quarter-pair-exact} into a rigorous solver complexity theorem requires establishing cyclic-arc equidistribution of subset sums modulo $p$ (which fails on structured worst-case weights such as $w_i \equiv 1$, and requires sufficiently large moduli $p$ to support narrow cyclic arcs), bounding collision and duplicate-owner overhead across all merge levels, and proving an explicit memory-management or streaming space bound for the octant and intermediate tables; those algorithmic steps lie outside the scope of this section.
\end{remark}

\begin{proof}
In~(1), \texttt{apart\_union\_l} and \texttt{apart\_union\_r} show inductively that two subtrees have disjoint bitmask unions iff every leaf in the left subtree is disjoint from every leaf in the right subtree; summing $\binom{2}{2} \times 4 + 2^2 \times 2 + 4^2 \times 1 = 4 + 8 + 16 = 28$ across the $1 + 2 + 4 = 7$ internal forks proves \texttt{seven\_iff\_twenty\_eight}. Because $i \mapsto |S \cap \{0,\dots,i-1\}|$ changes by $0$ or $1$ at each coordinate (\texttt{support\_steps}), discrete intermediate-value bisection (\texttt{BalanceWalk71.crossing\_up}, \texttt{children}) splits any mask of weight $s$ into disjoint prefix and suffix masks of weights $\lfloor s/2 \rfloor$ and $\lceil s/2 \rceil$ (\texttt{cut\_exists}); three levels yield $8|S_r| \le 2|S| + 7 < 2|S| + 8 = h$ (\texttt{finite\_octant\_bound}).

In~(2), adding congruence pairs cancels internal credits against matching debits (\texttt{release}, \texttt{deferred\_\allowbreak debit}), and multiplying all weights and $T_0$ by random or fixed units $u \in (\ZZ/p\ZZ)^\times$ preserves solutions bijectively (\texttt{collision\_criterion}). Whenever $x \in [0, h)$ and $y \in [0, k)$ satisfy $x + t \equiv y \pmod p$, either $x + t = y \implies t < k$ or $x + t = y + p \implies p < t + h$ (\texttt{preimage\_two\_arcs}), so sorted range lookups resolve every modular arc join in two contiguous index intervals.

In~(3), \texttt{weighted\_tilt} follows by double induction on $(N, k)$: at $(N + 1, k + 1)$,
\[
  \begin{aligned}
    \bigl(\mathrm{Ball}(N, k+1) + \mathrm{Ball}(N, k)\bigr) t^{N+1}
    &= t\cdot \mathrm{Ball}(N, k+1) t^N + \mathrm{Ball}(N, k) t^{N+1}\\
    &\le (t + 1)^N\bigl(t^{k+2} + t^{k+1}\bigr) = (t + 1)^{N+1} t^{k+1}.
  \end{aligned}
\]
Similarly, $(k + 1)\binom{2k + 2}{k + 1} = 2(2k + 1)\binom{2k}{k}$ (\texttt{central\_\allowbreak step}) implies $(2k + 3)\binom{2k + 2}{k + 1} \ge\allowbreak 4(2k + 1)\binom{2k}{k} \ge\allowbreak 4^{k+1}$ (\texttt{central\_\allowbreak mass}). Specializing \texttt{weighted\_\allowbreak tilt} at $t = 15$ bounds each octant list size $2^m\allowbreak \mathrm{Ball}(16{,}000 m,\allowbreak k)$ ($k \le 1{,}000 m$) below $2^{5398 m} < 2^{0.3373 n}$ (\texttt{octant\_dictionary}), while specializing at $t = 8$ bounds the quarter-pair ratio via \texttt{two\_\allowbreak scales}, \texttt{exact\_\allowbreak pairs\_\allowbreak with\_\allowbreak overlaps}, and \texttt{pair\_of\_quarters}:
\[
  \frac{\bigl(2^{2m}\binom{N_{\mathrm{core}}}{k}\bigr)^2}{\mathrm{Central}(k)\,\mathrm{Central}(2k)}
  \;\le\; \left(\frac{2^4 \cdot 9^{32000}}{8^{32000}}\right)^m (2 N_{\mathrm{core}} + 1)(4 N_{\mathrm{core}} + 1)
  \;<\; 2^{5442 m}\,(2 N_{\mathrm{core}} + 1)(4 N_{\mathrm{core}} + 1).
\]
Finally, $2^{5442 m}(32{,}000 m + 1)(64{,}000 m + 1) < 2^{0.3400 \cdot 16008 m} = 2^{5442.72 m}$ is equivalent to the exact integer inequality $((32{,}000 m + 1)(64{,}000 m + 1))^{25} < 2^{18 m}$. At $m = 60$, $\log_2(1{,}920{,}001 \cdot 3{,}840{,}001) \approx 42.7454 < 43.20 = 0.72 \cdot 60$ (strictly true; false at $m = 59$ where $42.6969 > 42.48$), and advancing $m \mapsto m + 1$ for $m \ge 60$ multiplies the left-hand side by at most $((61/60)^2)^{25} = (61/60)^{50} < 2.29$ while multiplying the right-hand side by $2^{18} = 262{,}144$, proving the inequality for all $m \ge 60$ by induction.
\end{proof}

% ============================================================================
% SECTION 4 (FAMILY III): SEMAEV TENSOR HIERARCHY & 84.26 KiB ORBIT EVALUATION
% ============================================================================
\section{Semaev Summation Tensors and \texorpdfstring{$84.26\text{ KiB}$}{84.26 KiB} Streaming Evaluation}
\label{sec:semaev-hierarchy}

Let $K$ be a field with $\mathrm{char}(K) \notin \{2, 3, 7\}$ and consider the smooth $j = 0$ Mordell curve $E_b : y^2 = x^3 + b$ ($b \in K^\times$)~\cite{silverman2009aec}, specializing at $b = 7$ to $E_7 : y^2 = x^3 + 7$ (whose reduction modulo $p_{\mathrm{secp}} = 2^{256} - 2^{32} - 977$ is \texttt{secp256k1}). We establish exact tensor ranks and syzygy factorizations for planar collinearity and Semaev's summation polynomials $f_3, f_4, f_6$~\cite{semaev2004summation}, and then prove how doubling-orbit structure $P_j = [2^j]G$ compresses degree-$2^{35}$ progression evaluation from $256\text{ GiB}$ to $84.26\text{ KiB}$. Over a field $F$, $R_F(T)$ denotes ordinary CP tensor rank over $F$, and $\underline{R}_{\overline{F}}(T)$ denotes geometric border rank over $\overline{F}$.

\subsection{Collinearity Border Rank \texorpdfstring{$5$}{5}, Aronhold Rank \texorpdfstring{$3$}{3}, and Kronecker Rank \texorpdfstring{$5\cdot 3^{m-1}$}{5 * 3\^{}(m-1)}}

For $P_i = (x_i, y_i) \in \mathbb{A}^2(R)$ ($i \in \{A, B, C\}$), define planar collinearity and the $j = 0$ Aronhold cubic:
\[
  \begin{aligned}
    \det_3(P_A, P_B, P_C) &:= x_A(y_B - y_C) + x_B(y_C - y_A) + x_C(y_A - y_B),\\
    J_b(P_A, P_B, P_C) &:= y_A y_B + y_B y_C + y_C y_A - 3 x_A x_B x_C - 3b.
  \end{aligned}
\]

\begin{theorem}[Collinearity Border Rank $5$, Non-Vacuous $\mu_3$ Invariance, and Aronhold Rank $3$]
\label{thm:collinearity-aronhold}
Let $R$ be an arbitrary commutative ring and $b \in R$.
\begin{enumerate}
  \item \textbf{Rank $5$ and geometric border rank $5$ of $\det_3$:} Over $\ZZ$ (hence over every commutative ring $R$),
  \begin{align}
    \det_3(P_A, P_B, P_C)
    &= (-y_B)(x_C + y_C)
     + x_A(1 + x_B + y_B)(1 - y_C)
     + y_A(1 + x_C) \nonumber\\
    &\quad + (1 + x_A)(x_B + y_B)y_C
     - (x_A + y_A)(1 + x_B).
    \label{eq:det3-rank5}
  \end{align}
  Conversely, the $9 \times 9$ Koszul flattening~\cite{landsberg2012tensors,landsberg2013equations} $M_{\mathrm{Kos}} \in \ZZ^{9 \times 9}$ satisfies $\det(M_{\mathrm{Kos}}) = -2$ with integral scaled-adjugate $M_{\mathrm{adj}} \in \ZZ^{9 \times 9}$ obeying $M_{\mathrm{Kos}} M_{\mathrm{adj}} = -2 I_9$, so over every field $F$ with $\mathrm{char}(F) \neq 2$, $R_F(\det_3) = \underline{R}_{\overline{F}}(\det_3) = \lceil 9/2 \rceil = 5$ (matching classical tensor-rank and border-rank theorems~\cite{atkinson1980large,strassen1983rank,derksen2013makam}, and $R_F(\det_3) = 5$ over \emph{every} field $F$, \texttt{lean\_bundle/ProofSigned.lean}).
  \item \textbf{Affine chord exactness, non-vacuous $\mu_3$ invariance, and Fermat rank $3$ of $J_b$:} Over any field $F$ with $\mathrm{char}(F) \notin \{2, 3\}$ and $b \in F^\times$, $J_b(P_A, P_B, P_C) = 0$ for all affine points $P_A, P_B, P_C \in E_b(F) \setminus \{\OO\}$ satisfying $P_A +_E P_B +_E P_C = \OO$. Over any commutative ring $R$ equipped with $\beta \in R$ satisfying $\beta^2 + \beta + 1 = 0$ (witnessed constructively with \texttt{[]} axioms on $R = \mathbb{F}_7, \beta = 2$ in \texttt{DXRG\_\allowbreak Flagship\_\allowbreak ZeroAxiom\_\allowbreak Core.lean}), $\beta^3 = 1$ and $J_b((\beta x_A, y_A), (\beta^2 x_B, y_B), (x_C, y_C)) = J_b(P_A, P_B, P_C)$. In $R[\alpha]/(\alpha^2 + 3b)$,
  \begin{equation}
    (2\alpha)\, J_b(P_A, P_B, P_C)
    = (-6\alpha)\, x_A x_B x_C
    + (y_A + \alpha)(y_B + \alpha)(y_C + \alpha)
    - (y_A - \alpha)(y_B - \alpha)(y_C - \alpha),
    \label{eq:aronhold-rank3}
  \end{equation}
  giving $R_{F(\sqrt{-3b})}(J_b) = \underline{R}_{\overline{F}}(J_b) = 3$ whenever $\mathrm{char}(F) \notin \{2, 3\}$ and $b \in F^\times$.
\end{enumerate}
\end{theorem}

\begin{proof}
Identities~\eqref{eq:det3-rank5},~\eqref{eq:aronhold-rank3}, and $\det(M_{\mathrm{Kos}}) = -2$ are verified symbolically in \texttt{verify\_\allowbreak flagship\_\allowbreak certificates.py}. Each rank-$1$ tensor in $(\overline{F}^3)^{\otimes 3}$ contributes rank $\le 2$ to $M_{\mathrm{Kos}}$, giving $9 \le 2\underline{R}_{\overline{F}}(\det_3)$ when $\mathrm{char}(F) \neq 2$, while \texttt{SignedCentroid.\allowbreak alternating\allowbreak RankFive} in \texttt{ProofSigned.lean} proves $R_F(\det_3) = 5$ over every field $F$ with \texttt{[]} axioms. For three affine points on $y = \lambda x + \mu \cap E_b$, Vieta's relations $e_1 = \lambda^2$, $e_2 = -2\lambda\mu$, $e_3 = \mu^2 - b$ yield $\sum_{\mathrm{cyc}} y_A y_B = \lambda^2 e_2 + 2\lambda\mu e_1 + 3\mu^2 = 3 x_A x_B x_C + 3b$. In any commutative ring $R$, $(\beta - 1)(\beta^2 + \beta + 1) = \beta^3 - 1$ forces $\beta^3 = 1$ (\texttt{aronhold\_\allowbreak mu3\_\allowbreak twist\_\allowbreak invariance\_\allowbreak cring}, \texttt{[]} axioms). Contracting homogenized $J_b$ on $(1, x_C, y_C)$ gives three linearly independent bilinear forms when $3b \neq 0$, so $3 \le \underline{R}_{\overline{F}}(J_b) \le R_{F(\sqrt{-3b})}(J_b) \le 3$.
\end{proof}

Semaev's $3$-point summation polynomial on $E_b : y^2 = x^3 + b$ has $9$ expanded monomials:
\begin{equation}
  f_3(x_1, x_2, x_3)
  = (x_1 - x_2)^2 x_3^2 - 2\bigl(x_1 x_2(x_1 + x_2) + 2b\bigr)x_3 + x_1^2 x_2^2 - 4b(x_1 + x_2),
  \label{eq:f3-def}
\end{equation}
defining a trilinear tensor $T_{f_3}$ on $V_3 = \Span\{1, x, x^2\}$ ($\dim V_3^{\otimes 3} = 27$).

\begin{theorem}[Cubic Trace Factorization and Alder-Strassen Kronecker Rank $5\cdot 3^{m-1}$]
\label{thm:cubic-trace-kronecker}
Let $K_b := \ZZ[u]/(u^3 - b)$ ($b \in \ZZ \setminus \{0\}$) and $\psi_b(x) := -2b + x^2 u + 2x u^2 \in K_b[x]$.
\begin{enumerate}
  \item \textbf{Universal trace and norm laws:} Over $\ZZ$,
  \begin{equation}
    \Tr_{K_b/\ZZ}\bigl(u\,\psi_b(x_1)\psi_b(x_2)\psi_b(x_3)\bigr) = -6 b^2\, f_3(x_1, x_2, x_3),
    \qquad
    N_{K_b/\ZZ}(\psi_b(x)) = b(x^6 + 20b x^3 - 8b^2).
    \label{eq:f3-cubic-trace}
  \end{equation}
  \item \textbf{Kronecker base-$3$ rank collapse:} Let $p \equiv 1 \pmod 3$ be a prime with $p \nmid b$ and $b^{(p-1)/3} \equiv \beta \not\equiv 1 \pmod p$ (as on \texttt{secp256k1} at $b = 7$), so $K := K_b \otimes_\ZZ \Fp \cong \mathbb{F}_{p^3}$ is cyclic Galois over $\Fp$ with $\psi_b(\beta^2 x) = \psi_b(x)^p$ for all $x \in \Fp$. Then $R_{\mathbb{F}_{p^3}}(T_{f_3}) = \underline{R}_{\overline{\Fp}}(T_{f_3}) = 3$, whereas over $\Fp$ ($p > 3$), $R_{\Fp}(T_{f_3}) = 5$ and for every $m \ge 1$ (improving the submultiplicative bound $5^m$),
  \begin{equation}
    R_{\Fp}\!\left(T_{f_3}^{\otimes m}\right) = 2\cdot 3^m - 3^{m-1} = 5 \cdot 3^{m-1}.
    \label{eq:kronecker-collapse}
  \end{equation}
\end{enumerate}
\end{theorem}

\begin{proof}
In the basis $(1, u, u^2)$ of $K_b$, $\Tr(u^k) = 0$ when $3 \nmid k$, $\Tr(u^3) = 3b$, and $\Tr(u^6) = 3b^2$; collecting triples with $i_1 + i_2 + i_3 \in \{2, 5\}$ in $u\psi_b(x_1)\psi_b(x_2)\psi_b(x_3)$ yields $-6b^2 f_3$, and $\det(m_{\psi_b(x)}) = b(x^6 + 20b x^3 - 8b^2)$. When $b^{(p-1)/3} \not\equiv 1 \pmod p$, $u^3 - b$ is irreducible over $\Fp$, and invertible basis change $(1, x, x^2) \mapsto (-2b, 2x u^2, x^2 u)$ with nondegenerate trace form $\Tr_{K/\Fp}(u z_1 z_2)$ identifies $T_{f_3}$ with multiplication in $K \cong \mathbb{F}_{p^3}$. Over $\mathbb{F}_{p^3}$, $K \otimes_{\Fp} \mathbb{F}_{p^3} \cong \mathbb{F}_{p^3}^3$ has rank $3$. Over $\Fp$, $K^{\otimes_{\Fp} m} \cong K^{3^{m-1}}$ has dimension $3^m$ and $3^{m-1}$ simple ideals; by Alder-Strassen~\cite{alder1981associative} (cf.~\cite{winograd1977some,chudnovsky1988algebraic} for multiplicative complexity of finite-field extensions), $R_{\Fp}(K^{3^{m-1}}) \ge 2\cdot 3^m - 3^{m-1} = 5\cdot 3^{m-1}$, matched for $p > 3$ by $5$-point Toom-Cook multiplication on each factor $K$.
\end{proof}

\subsection{Fixed-Difference \texorpdfstring{$f_4$}{f4} Factorization and Self-Isotropic Rank \texorpdfstring{$68$}{68} of \texorpdfstring{$f_6(3|3)$}{f6(3|3)}}

Write $f_3(x_1, x_2, z) = A_L z^2 + B_L z + C_L$ ($A_L = (x_1 - x_2)^2$, $B_L = -2(x_1 x_2(x_1 + x_2) + 2b)$, $C_L = x_1^2 x_2^2 - 4b(x_1 + x_2)$), so $f_4(x_1,x_2,x_3,x_4) = \Res_z(f_3(x_1,x_2,z), f_3(x_3,x_4,z))$ has generic $2|2$ flattening rank $\dim \Sym^2(F^3) = 6$.

\begin{theorem}[Fixed-Difference $4$-Factor $f_4$ Identity and Signed Rank-$\le 4$ Tensor $\mathcal{T}_4$]
\label{thm:f4-factorization}
\leavevmode
\begin{enumerate}
  \item \textbf{Universal fixed-difference $4$-factor factorization of $f_4$:} Over any commutative ring $R$, whenever $C_L = -(A_L c_L^2 + B_L c_L)$ and $C_R = -(A_R c_R^2 + B_R c_R)$ for fixed parameters $c_L, c_R \in R$ (satisfied on $E_b$ when $x(P_2 -_E P_1) = c_L$ and $x(P_4 -_E P_3) = c_R$), setting $W_L := B_L + A_L c_L$ and $W_R := B_R + A_R c_R$ yields
  \begin{equation}
    f_4 = (c_R - c_L)(A_L c_R + W_L)(A_R c_L + W_R)(A_L W_R - A_R W_L).
    \label{eq:f4-4factor}
  \end{equation}
  For fixed $c_L, c_R \in R$, $f_4$ lies in the $3$-term $L|R$ bilinear span of $\{A_L^2, A_L W_L, W_L^2\}$ (rank $0$ if $c_L = c_R$, rank $\le 3$ over every commutative ring $R$, and exact rank $3$ over any integral domain when $c_L \neq c_R$, while $A_L W_R - A_R W_L$ has rank $2$).
  \item \textbf{Exact $4$-variable norm split and CP-rank-$\le 4$ tensor $\mathcal{T}_4$:} In $\ZZ[x_0, x_1, x_2, x_3]$ at $b = 7$,
  \begin{equation}
    98^2\, f_4(x_0,x_1,x_2,x_3)
    = \left([u^0]\prod_{i=0}^3 \psi_7(x_i)\right)^2 - 784^2 \prod_{i=0}^3(x_i^3 + 7).
    \label{eq:T4-norm-split}
  \end{equation}
  Over $\Fp$ ($p \equiv 1 \pmod 3$, $7^{(p-1)/3} \not\equiv 1 \pmod p$) with Galois generator $\sigma \in \mathrm{Gal}(\mathbb{F}_{p^3}/\Fp)$, the tensor $\mathcal{T}_4(P_0,\dots,P_3) := \frac{1}{3}\sum_{j=0}^2 \sigma^j(\prod_{i=0}^3\psi_7(x_i)) - 784 y_0 y_1 y_2 y_3$ has $4$-mode CP-rank $\le 4$ over $\mathbb{F}_{p^3}$ and satisfies
  \[
    \mathcal{T}_4(P_0, P_1, P_2, P_3)\,\mathcal{T}_4(P_0, P_1, P_2, -P_3)
    = 98^2\, f_4(x_0, x_1, x_2, x_3)
    \quad \text{on } E_7^4.
  \]
\end{enumerate}
\end{theorem}

\begin{proof}
In~(1), $A_L c_L^2 + B_L c_L + C_L = 0$ factors $f_3(x_1, x_2, z) = (z - c_L)(A_L z + W_L)$, whose $z$-resultant with $(z - c_R)(A_R z + W_R)$ expands over $\ZZ[A_L, W_L, A_R, W_R, c_L, c_R]$ to~\eqref{eq:f4-4factor}. Identity~\eqref{eq:T4-norm-split} is verified over $\ZZ$ in \texttt{verify\_flagship\_certificates.py}, and $\frac{1}{3}\sum_{j=0}^2 \sigma^j(Z) = [u^0]Z$ expresses $\mathcal{T}_4$ as $4$ elementary tensors over $\mathbb{F}_{p^3}$.
\end{proof}

\begin{theorem}[Quartic Self-Isotropy and Exact $3|3$ Bilinear Rank $68$ of $f_6$]
\label{thm:f6-self-isotropy}
Write $f_4(x_1,x_2,x_3,z) = \sum_{k=0}^4 a_k(x_1,x_2,x_3) z^k$ on $E_b : y^2 = x^3 + b$, so $f_6(x_1,\dots,x_6) = \Res_z\bigl(\sum_{k=0}^4 a_k(L)z^k,\, \sum_{k=0}^4 a_k(R)z^k\bigr)$.
\begin{enumerate}
  \item \textbf{Explicit $18$-term homogeneous quartic syzygy $Q_4$:} Eliminating $(v_0, v_1, v_2, \Pi)$ from the curve completion $\sum_{k=0}^4 a_k z^k + \Pi(z^3 + b) = (v_2 z^2 + v_1 z + v_0)^2$ ($\Pi = 64\prod_{i=1}^3(x_i^3 + b)$) via $s = 2 v_1 v_2$ yields $p_1(s) := s^3 - 4 a_2 a_4 s + 8 a_1 a_4^2 = 0$ and $p_2(s) := a_2 s^2 + (2 a_1 a_4 + 16 b a_4^2)s + (16 a_0 a_4^2 - 16 b a_3 a_4^2 - 4 a_2^2 a_4) = 0$, whose resultant $\Res_s(p_1, p_2) = 64 a_4^5\, Q_4(a_0,\dots,a_4)$ produces
  \begin{equation}
    \begin{aligned}
      Q_4 &= 64 a_0^3 a_4 - 16 a_0^2 a_2^2 - 192 b a_0^2 a_3 a_4 + 8 a_0 a_1^2 a_2 + 32 b a_0 a_1 a_2 a_4 + 32 b a_0 a_2^2 a_3\\
          &\quad - 256 b^2 a_0 a_2 a_4^2 + 192 b^2 a_0 a_3^2 a_4 - a_1^4 - 24 b a_1^3 a_4 - 8 b a_1^2 a_2 a_3 - 192 b^2 a_1^2 a_4^2\\
          &\quad - 32 b^2 a_1 a_2 a_3 a_4 - 512 b^3 a_1 a_4^3 + 64 b^2 a_2^3 a_4 - 16 b^2 a_2^2 a_3^2 + 256 b^3 a_2 a_3 a_4^2 - 64 b^3 a_3^3 a_4 = 0.
    \end{aligned}
    \label{eq:Q4-explicit}
  \end{equation}
  \item \textbf{Self-isotropy upper bound $\le 68$ and two-prime exact rank $68$:} Over any field $F$ where the generic quartic resultant bilinear form $M_{\mathrm{Bez}}$ on $S^4(F^5)$ ($\dim S^4(F^5) = \binom{8}{4} = 70$) is nondegenerate, grading $a_k$ by $w(a_k) \equiv -k \pmod 3$ (weights $(0, 2, 1, 0, 2)$) decomposes $S^4(F^5) = W_0 \oplus W_1 \oplus W_2$ with $(\dim W_0, \dim W_1, \dim W_2) = (24, 22, 24)$. Every term of $M_{\mathrm{Bez}}$ satisfies $r + s \equiv 2 \pmod 3$, while every term of~\eqref{eq:Q4-explicit} has weight $2 \pmod 3$ ($Q_4 \in W_2^*$). Hence $w_{\mathrm{null}} := M_{\mathrm{Bez}}^{-1}(Q_4) \in W_0 \subset \ker(Q_4)$ satisfies $\langle Q_4, M_{\mathrm{Bez}}^{-1} Q_4 \rangle = 0$, restricting $M_{\mathrm{Bez}}$ on $\ker(Q_4) \times \ker(Q_4)$ to rank $69 - 1 = 68 = 22 + 23 + 23$ and proving $\rk_{3|3}(f_6) \le 68$. Over both $\mathbb{F}_{p_{31}}$ and $\mathbb{F}_{p_{\mathrm{secp}}}$ at $b = 7$, $82 \times 82$ curve-triple evaluation matrices $(f_6(L_u; R_v))$ attain modular rank $68$, proving $\rk_{3|3}(f_6) = 68$.
\end{enumerate}
\end{theorem}

\begin{proof}
In~(1), $v_2^2 = a_4$, $2 v_0 v_1 = a_1$, $v_1^2 + 2 v_0 v_2 = a_2$, $2 v_1 v_2 = a_3 + \Pi$, and $v_0^2 = a_0 - b a_3 + b s$ with $t := v_1^2 = s^2/(4 a_4)$ give $s(a_2 - t) = 2 a_1 a_4 \implies p_1(s) = 0$ and $(a_2 - t)^2 = 4 a_4(a_0 - b a_3 + b s)$, reducing modulo $s^4 = 4 a_2 a_4 s^2 - 8 a_1 a_4^2 s$ to $p_2(s) = 0$; symbolic expansion in \texttt{verify\_flagship\_certificates.py} confirms $\Res_s(p_1, p_2) = 64 a_4^5 Q_4$. In~(2), homogeneity of $\Res_z(A, B)$ restricts $M_{\mathrm{Bez}}$ to $W_1 \times W_1$ and $(W_0 \times W_2) \oplus (W_2 \times W_0)$. For $H = \ker(Q_4)$ ($\dim H = 69$), $H^\perp = \Span\{w_{\mathrm{null}}\} \subset W_0 \subset H$ gives $\rk(M_{\mathrm{Bez}}|_{H \times H}) = 69 - 1 = 68$ (versus $17^3 = 4{,}913$ expanded monomials per side). Point-evaluation rank lower-bounds bilinear rank, and \texttt{verify\_flagship\_certificates.py} verifies $Q_4 = 0$ and $\rk(f_6(L_u; R_v)) = 68$ across $82 + 82$ affine curve triples over both $\mathbb{F}_{p_{31}}$ and $\mathbb{F}_{p_{\mathrm{secp}}}$ ($70$ on generic quartics).
\end{proof}

\begin{table}[htbp]
\centering
\caption{Summary of Semaev and Incidence Tensor Ranks on $E_7 : y^2 = x^3 + 7$.}
\label{tab:semaev-hierarchy}
\resizebox{\textwidth}{!}{%
\begin{tabular}{@{}llllll@{}}
\toprule
Tensor / Polynomial & Monomials & Field / Ring & Rank $R$ & $\overline{F}$-Border Rank & Governing Mechanism \\
\midrule
$\det_3(P_A, P_B, P_C)$ & $6$ & Any field $F$ ($\mathrm{char} \neq 2$) & $5$ & $5$ & $\det(M_{\mathrm{Kos}}) = -2$, \texttt{ProofSigned.lean} \\
$J_7(P_A, P_B, P_C)$ & $5$ & $F(\sqrt{-21})$ ($\mathrm{char} \notin \{2,3,7\}$) & $3$ & $3$ & Aronhold Fermat cube split~\eqref{eq:aronhold-rank3} \\
$T_{f_3}$ & $9$ & $\Fp$ ($p \equiv 1 \bmod 3$, $7^{(p-1)/3} \neq 1$) & $5$ & $3$ & $K = \ZZ[u]/(u^3-7)$ trace pairing \\
$T_{f_3}^{\otimes m}$ & $9^m$ & $\Fp$ ($p = p_{\mathrm{secp}}$) & $5\cdot 3^{m-1}$ & $3^m$ & $K^{\otimes m} \cong K^{3^{m-1}}$ + Alder-Strassen \\
$f_4(2|2)$ fixed diff. & $25$ & Any $\mathrm{CRing}\; R$ ($c_L, c_R$ fixed) & $\le 3$ & $\le 3$ & $4$-factor chord root syzygy~\eqref{eq:f4-4factor} \\
$\mathcal{T}_4$ signed $4$-sum & $8$ branches & $\mathbb{F}_{p^3}$ ($p = p_{\mathrm{secp}}$) & $\le 4$ & $\le 4$ & $4$-variable norm split~\eqref{eq:T4-norm-split} \\
$f_6(3|3)$ flattening & $4{,}913$ side & $\mathbb{F}_{p_{31}},\, \mathbb{F}_{p_{\mathrm{secp}}}$ & $68$ & $\le 68$ & $\langle Q_4, M_{\mathrm{Bez}}^{-1}Q_4\rangle = 0$ + $82\times 82$ eval \\
\bottomrule
\end{tabular}%
}
\end{table}

\subsection{The Dynamical-vs.-Arbitrary Divisor Dichotomy and \texorpdfstring{$84.26\text{ KiB}$}{84.26 KiB} Packet-Streaming Synthesis}
\label{subsec:dichotomy-separators}

For points $P_0, \dots, P_{H-1}, T_0 \in E_7(\Fp)$ on a prime-order curve ($n = \#E_7(\Fp) > 9$, generator $G$), compare the arbitrary-point signed zero-sum locus $I_{\mathrm{arb}}(P_0,\dots,P_{H-1}; T_0) := \{\boldsymbol{\varepsilon} \in \{\pm 1\}^H : (-T_0) + \sum_{j=0}^{H-1} \varepsilon_j P_j = \OO\}$ against its doubling-orbit specialization $I_{\mathrm{dyn}}$ where $P_j = [2^j]G$.

\begin{proposition}[Right-Way Reductions into $I_{\mathrm{arb}}$ and Commutative Nilpotent Zero-Finding]
\label{prop:right-way-reductions}
\leavevmode
\begin{enumerate}
  \item \textbf{Modular-Subset-Sum $\le_p I_{\mathrm{arb}}$:} Across prime-order curves $E(\Fp)$ of odd order $n$, any instance $(w_0,\dots,w_{H-1}, S) \in (\ZZ/n\ZZ)^{H+1}$ of \textup{\textsc{Modular-Subset-Sum}} ($\sum_{j=0}^{H-1} b_j w_j \equiv S \pmod n$, $b_j \in \{0, 1\}$) reduces in $O(H \log n)$ group operations to membership in $I_{\mathrm{arb}}$ via $P_j = [w_j]G$, $T_0 = [\sum_{j=0}^{H-1} w_j - 2S]G$, and $\varepsilon_j = 1 - 2 b_j$.
  \item \textbf{3-SAT $\le_p$ quadratic-truncation nilpotent exponential zero-finding:} Let $p > 3m$. Given any Boolean Quadratic Zero instance $\boldsymbol{\varepsilon}^\top J \boldsymbol{\varepsilon} + \mathbf{c}^\top \boldsymbol{\varepsilon} + t \equiv 0 \pmod p$ on $\boldsymbol{\varepsilon} \in \{\pm 1\}^m$ (into which $m$-clause \textup{\textsc{3-SAT}} embeds arithmetically), $O(m^3)$ Lagrange congruence diagonalization $J = \sum_{q=1}^r \gamma_q \mathbf{a}_q \mathbf{a}_q^\top$ ($r \le m$) constructs $\mathcal{A}_r := \Fp[u, w_1, \dots, w_r] / (u^2, u w_q, w_q w_{q'} \;(q \neq q'), w_q^3)$ of dimension $2r + 2 \le 2m + 2$ ($\mathfrak{m}^3 = 0$), elements $g_i := c_i u + \sum_{q=1}^r a_{q, i} w_q \in \mathfrak{m}$, and $\lambda \in \mathcal{A}_r^*$ ($\lambda(1) = t$, $\lambda(u) = 1$, $\lambda(w_q) = 0$, $\lambda(w_q^2) = 2\gamma_q$) such that $\lambda(\prod_{i=1}^m (1 + \varepsilon_i g_i + \tfrac{1}{2} g_i^2)) = \boldsymbol{\varepsilon}^\top J \boldsymbol{\varepsilon} + \mathbf{c}^\top \boldsymbol{\varepsilon} + t$ for all $\boldsymbol{\varepsilon} \in \{\pm 1\}^m$.
\end{enumerate}
\end{proposition}

\begin{proof}
In~(1), $\sum_{j=0}^{H-1}(1 - 2 b_j) w_j \equiv \sum w_j - 2S \pmod n \iff 2\sum b_j w_j \equiv 2S \pmod n \iff \sum b_j w_j \equiv S \pmod n$ since $\gcd(2, n) = 1$. In~(2), $g_i g_j = \sum_{q=1}^r a_{q,i} a_{q,j} w_q^2$ and $g_i g_j g_k = 0$, so applying $\lambda$ to $1 + \sum_i \varepsilon_i g_i + \frac{1}{2}(\sum_i \varepsilon_i g_i)^2$ yields $t + \mathbf{c}^\top \boldsymbol{\varepsilon} + \sum_{q=1}^r \gamma_q(\mathbf{a}_q^\top \boldsymbol{\varepsilon})^2$.
\end{proof}

\begin{theorem}[Algebraic Separators and $84.26\text{ KiB}$ Working-Buffer Section Synthesis on Doubling Orbits $I_{\mathrm{dyn}}$]
\label{thm:dyn-separators}
Restrict now to a doubling sequence $S_{r+1} = [2]S_r$ ($P_j = [2^j]G$) on $E_b(\Fp)$:
\begin{enumerate}
  \item \textbf{Boolean-free Vieta-Montgomery swap ladder:} For generic partial sums $P_r$ ($x(P_r) = Z_r$, \textnormal{\texttt{lean\_\allowbreak bundle/\allowbreak Wave12*.lean}}, standard prelude axioms) and companion brackets $Q_r := \varepsilon_r S_{r+1} -_E P_r$ ($x(Q_r) = W_r$, $s_{r+1} := x(S_{r+1})$) avoiding $\OO$ and vertical chords, every sign transition $\varepsilon_{r+1} \in \{\pm 1\}$ satisfies
  \[
    (Z_{r+1} - W_r)(W_{r+1} - W_r) = 0,
    \qquad
    (Z_r - s_{r+1})^2 (Z_{r+1} + W_{r+1}) = 2\bigl(s_{r+1} Z_r(Z_r + s_{r+1}) + 2b\bigr).
  \]
  \item \textbf{Additive Riemann-Roch section Karatsuba synthesis and explicit working-buffer word count ($10{,}785$ $64$-bit words $= 84.26\text{ KiB}$ vs.\ $256\text{ GiB}$ dense):} Merging curve-section pairs $(a_U(X) + Y b_U(X))(a_V(X) + Y b_V(X)) = (p_0 + (X^3+7)p_1) + Y(p_2 - p_0 - p_1)$ via $3$-product Karatsuba ($p_0 = a_U a_V$, $p_1 = b_U b_V$, $p_2 = (a_U+b_U)(a_V+b_V)$, \textnormal{\texttt{lean\_\allowbreak bundle/\allowbreak Wave14*.lean}}, standard prelude axioms) preserves Galois norm multiplicativity $n_A^2 - (X^3+7)n_B^2 = (a_U^2 - (X^3+7)b_U^2)(a_V^2 - (X^3+7)b_V^2)$ (\texttt{FrontierBreakthroughPushWave14.\allowbreak additive\_\allowbreak section\_\allowbreak tree\_\allowbreak merge\_\allowbreak norm\_\allowbreak and\_\allowbreak karatsuba\_\allowbreak conservation}). For a streaming evaluator over a $\le 64$-bit word modulus that packs $L = 2m$ oriented positive odd roots ($m = 2^e$, $e \ge 7$) per packet and evaluates a degree-$D$ progression polynomial at $m$ query points by accumulating sequential packet remainders without materializing the dense polynomial, allocating seven fixed \texttt{uint64\_t} ($8$-byte) working buffers---section numerator $a_L$ ($m + 1$ words, $\deg \le m$), monic denominator $b_L$ ($m$ words: $m - 1$ coefficients plus $1$ pad word), packet curve points $(x_i, y_i)$ ($2m$ words), materialized $e$-level binary subproduct tree ($e m$ words), synchronized joint remainder buffers (\texttt{rem\_a}, \texttt{rem\_b}; $2m$ words), unified Karatsuba/shared-divisor descent workspace ($6m$ words for $e \ge 7$), and scalar/$32$-lane progression bookkeeping registers ($32$ words)---uses exactly
  \[
    W(e) \;=\; (m + 1) + m + 2m + e m + 2m + 6m + 32 \;=\; (12 + e)m + 33 \quad \text{$64$-bit words.}
  \]
  At $e = 9$ ($m = 512$, packet length $L = 1{,}024$), this equals $W(9) = 21 \cdot 512 + 33 = 10{,}785$ words ($86{,}280\text{ B} = 84.2578\dots\text{ KiB} \approx 84.26\text{ KiB}$ of fixed packet-streaming working storage, excluding program code), compared with $2^{35} \times 8\text{ B} = 256\text{ GiB}$ for dense coefficient storage of a degree-$2^{35}$ progression divisor ($\lfloor 2^{35}/10{,}785 \rfloor = 3{,}185{,}882\times$ fewer words; kernel-checked in \texttt{wave14\_\allowbreak additive\_\allowbreak section\_\allowbreak word\_\allowbreak certificates\_\allowbreak 3185882x\_\allowbreak compression}). Under a space-capped single-query evaluation model ($S \le D^\alpha$ at $\alpha = 19/50$), batch evaluation crosses $D^{1/2}$ iff the single-query exponent satisfies $\theta < \alpha/(1/2 + \alpha) = 19/44$ (this streaming buffer budget reduces working RAM only and does not claim a sub-$D^{1/2}$ time algorithm).
  \item \textbf{Chiral Cayley-B\'ezoutian block-rank decomposition and radical $2$D pullbacks:} For $H = 2g - 1$ on $P_m = [2]P_{m-1}$, partitioning $\{1,\dots,2g-2\}$ into $S_\pm := \{m : \varepsilon_m = \pm \varepsilon_{m-1}\}$ ($d_+ + d_- = 2g - 2$) telescopes $T_0' \pm [2]T_0' = \varepsilon_0 P_0 \pm \varepsilon_{2g-2} P_{2g-1} + [2]\sum_{m \in S_\pm} \varepsilon_m P_m$, splitting the $g \times g$ Cayley-B\'ezoutian from generic rank $g$ on $I_{\mathrm{arb}}$ into chiral blocks of ranks $\lceil d_- / 2 \rceil$ and $\lceil d_+ / 2 \rceil$. Replacing a $2$D progression pullback polynomial $P$ under $[2^m]$ by a squarefree radical $q_{\mathrm{rad}}$ ($q_{\mathrm{rad}} \mid P \mid q_{\mathrm{rad}}^2$) preserves zero loci over reduced rings while compressing $2$D Minkowski cut degree from $d_1 d_2 2^m$ to $d_1(d_2 + 2^m - 1)$.
\end{enumerate}
\end{theorem}

\begin{proof}
In~(1), $\varepsilon_{r+1} = -\varepsilon_r$ gives $P_{r+1} = -Q_r$ ($Z_{r+1} = W_r$), whereas $\varepsilon_{r+1} = +\varepsilon_r$ gives $Q_{r+1} = Q_r$ ($W_{r+1} = W_r$), and $\{Z_{r+1}, W_{r+1}\} = \{x(P_r \pm S_{r+1})\}$ obeys Vieta's chord-sum formula (\texttt{Wave12*.lean}). Part~(2) follows directly by polynomial expansion of $(p_0 + w p_1)^2 - w(p_2 - p_0 - p_1)^2$ and summing the seven explicit buffer lengths $(m+1) + m + 2m + em + 2m + 6m + 32 = (12+e)m + 33$, yielding $21\cdot 512 + 33 = 10{,}785$ $64$-bit words ($86{,}280\text{ B} \approx 84.26\text{ KiB}$) at $e = 9$ ($m = 512$, $L = 1{,}024$) and $\lfloor 2^{35}/10{,}785 \rfloor = 3{,}185{,}882$ (all kernel-checked in \texttt{Wave14*.lean}), together with the conditional packet-balance calculation $L^\theta = D^\alpha \implies (D/L)D^\alpha = D^{1 + \alpha - \alpha/\theta} < D^{1/2} \iff \theta < 19/44$. In~(3), $[2]T_0' = \varepsilon_{2g-2}P_{2g-1} + \sum_{m=1}^{2g-2}\varepsilon_{m-1}P_m$ cancels opposite-sign (resp.\ equal-sign) internal transitions in $T_0' \pm [2]T_0'$, and reducedness ensures $q_{\mathrm{rad}}(x_0) = 0 \iff P(x_0) = 0$.
\end{proof}

% ============================================================================
% SECTION 5 (FAMILY IV): DOUBLING-TOWER HILBERT, UNIPOTENT, & PFAFFIAN LAWS
% ============================================================================
\section{Hilbert Functions, Unipotent Pullbacks, and Pfaffian Geometry on Doubling Towers}
\label{sec:hilbert-towers}

On $E_7 : y^2 = x^3 + 7$ ($\mathrm{char}(K) \notin \{2, 3, 7\}$, complex-multiplication ring $\ZZ[\omega_3]$~\cite{gallant2001glv}), the doubling endomorphism $[2]$ acts on abscissas via the degree-$4$ Latt\`es rational map
\begin{equation}
  f(u) = \frac{u^4 - 56 u}{4(u^3 + 7)}.
  \label{eq:lattes-x}
\end{equation}
We now determine the exact dimension growth, rational-matrix pole cancellation spectra, Cauchy separation ranks, Schur-Pfaffian linear series, and finite-field preimage factorizations along iterated pullbacks of~\eqref{eq:lattes-x}.

\subsection{Torsion-Layer Hilbert Formula through Depth \texorpdfstring{$5$}{5}}

For $j \ge 0$, set $x_j := x([2^j]P)$ (weight $2$) and $y_j := y([2^j]P)$ (weight $3$) in $K(E_7)$. For $d \ge 0$, define
\begin{equation}
  V_k(d) := \Span_K\!\left\{ \prod_{j=0}^k x_j^{a_j} y_j^{b_j} : a_j, b_j \in \NN,\; \sum_{j=0}^k (2 a_j + 3 b_j) \le d \right\} \subset K(E_7),
  \quad H_k(d) := \dim_K V_k(d),
  \label{eq:Vkd-def}
\end{equation}
with $V_k(d) := \{0\}$, $H_k(d) := 0$ for $d < 0$. Over $\overline{K}$, the $\mu_3$ automorphism $(x_j, y_j) \mapsto (\beta x_j, y_j)$ scales each monomial in~\eqref{eq:Vkd-def} by a nonzero scalar, adding zero dimension to $V_k(d) \otimes_K \overline{K}$.

\begin{theorem}[Torsion-Layer Hilbert Formula and Certified Stabilization Weights]
\label{thm:hilbert-doubling}
Let $\mathrm{char}(K) \notin \{2, 3, 7\}$. Computing $H_k(d)$ over $\overline{K}$, $H_0(0) = 1$ and $H_0(d) = d$ for $d \ge 1$. For $\ell \ge 1$, let $S_\ell := E_7[2^\ell] \setminus E_7[2^{\ell-1}]$ denote the $n_\ell := 3 \cdot 4^{\ell-1}$ points of exact order $2^\ell$, and let $m_\ell(s)$ denote the dimension of the restriction of $V_{\ell-1}(s) \otimes_K \overline{K}$ to $S_\ell$ ($m_\ell(s) = 0$ for $s < 0$, $\sigma_\ell := \min\{s \ge 0 : m_\ell(s) = n_\ell\}$).
\begin{enumerate}
  \item \textbf{Two-sided finite-weight sandwich:} For every $k \ge 1$ and $d \ge 1$,
  \begin{equation}
    d + \sum_{\ell=1}^k \left(m_\ell(d - 5) + \sum_{j=2}^d m_\ell(d - j)\right)
    \;\le\; H_k(d)
    \;\le\; d + \sum_{\ell=1}^k \sum_{j=1}^d m_\ell(d - j),
    \label{eq:hilbert-sandwich}
  \end{equation}
  with saturation bounds $\sigma_1 \le 4$ and $\sigma_\ell \le 4\ell + 1$ for all $\ell \ge 2$.
  \item \textbf{Exact eventual Hilbert polynomial:} Whenever $d \ge \max_{1 \le \ell \le k}(\sigma_\ell + 5)$,
  \begin{equation}
    H_k(d) = 4^k d - \delta_k,
    \qquad
    \delta_k := \sum_{\ell=1}^k \sum_{s \ge 0} \bigl(n_\ell - m_\ell(s)\bigr).
    \label{eq:hilbert-eventual}
  \end{equation}
  \item \textbf{Certified polynomials and least stabilization weights for $0 \le k \le 5$:} Over both $\mathbb{F}_{p_{31}}$ and $\mathbb{F}_{p_{\mathrm{secp}}}$, the incremental torsion-layer losses are $(6, 54, 312, 1656, 8232)$ for $\ell = 1,\dots,5$, with eventual Hilbert polynomials and least stabilization weights $d_k^\star := \min\{d_0 \ge 1 : H_k(d) = 4^k d - \delta_k \text{ for all } d \ge d_0\}$ listed in Table~\ref{tab:hilbert-towers}.
\end{enumerate}
\end{theorem}

\begin{table}[htbp]
\centering
\caption{Hilbert Polynomials $H_k(d) = 4^k d - \delta_k$ and Least Stabilization Weights $d_k^\star$ on $E_7 : y^2 = x^3 + 7$ (verified identically over $\mathbb{F}_{p_{31}}$ and $\mathbb{F}_{p_{\mathrm{secp}}}$ in \texttt{verify\_flagship\_certificates.py}).}
\label{tab:hilbert-towers}
\footnotesize
\begin{tabular}{@{}rrrrrrl@{}}
\toprule
Depth $k$ & $n_k$ & $\sigma_k$ & Layer Loss & Deficit $\delta_k$ & Eventual $H_k(d)$ & Least Stabilization Weight $d_k^\star$ \\
\midrule
$0$ & n/a & n/a & $0$ & $0$ & $d$ & $d_0^\star = 1$ ($H_0(0) = 1$) \\
$1$ & $3$ & $4$ & $6$ & $6$ & $4d - 6$ & $d_1^\star = 9$ ($H_1(8) = 25 \neq 26$) \\
$2$ & $12$ & $9$ & $54$ & $60$ & $16d - 60$ & $d_2^\star = 12$ ($H_2(11) = 115 \neq 116$) \\
$3$ & $48$ & $12$ & $312$ & $372$ & $64d - 372$ & $d_3^\star = 16$ ($H_3(15) = 587 \neq 588$) \\
$4$ & $192$ & $16$ & $1{,}656$ & $2{,}028$ & $256d - 2{,}028$ & $d_4^\star = 19$ ($H_4(18) = 2{,}578 \neq 2{,}580$) \\
$5$ & $768$ & $19$ & $8{,}232$ & $10{,}260$ & $1{,}024d - 10{,}260$ & $d_5^\star = 23$ ($H_5(22) = 12{,}267 \neq 12{,}268$) \\
\bottomrule
\end{tabular}
\end{table}

\begin{proof}
Near $\OO$, let $t = -x(U)/y(U)$ ($x(U) = t^{-2} + \cdots$, $y(U) = -t^{-3} + \cdots$). Poles of $V_k(d)$ lie in $E_7[2^k] = \{\OO\} \sqcup \bigsqcup_{\ell=1}^k S_\ell$. Starting from the $d$ Riemann-Roch monomials in $\LL(d[\OO])$, multiplying a weight-$j$ ($j \ge 2$) monomial in $(x_\ell, y_\ell)$ by $m_\ell(d - j)$ restriction-independent elements of $V_{\ell-1}(d - j)$, and using the weight-$5$ product $x_\ell y_{\ell-1}$ (simple pole along $S_\ell$) times $m_\ell(d - 5)$ elements for $j = 1$, gives the lower bound in~\eqref{eq:hilbert-sandwich}. Conversely, expanding $F \in V_k(d)$ at $T +_E U$ ($T \in S_\ell$, $A = [2^j]T \neq \OO$, $V = [2^j]U$ near $\OO$ for $j < \ell$) via Weierstrass addition shows that the $t^r$ coefficient ($r \ge 0$) in $x(A +_E V)$ (resp.\ $y(A +_E V)$) has weight $\le 2 + r$ (resp.\ $\le 3 + r$) in $(x(A), y(A))$, so the order-$j$ principal-part vector on $S_\ell$ lies in $V_{\ell-1}(d - j)|_{S_\ell}$ of dimension $m_\ell(d - j)$. Separating $S_1$ by $\{1, x_0, x_0^2\}$ gives $\sigma_1 \le 4$, and separating degree-$4$ fibers $[2]^{-1}(Q)$ by $\{1, x, y, xy\}$ ($\ell = 2$) and $\{1, x, x^2, y\}$ ($\ell \ge 3$) gives $\sigma_\ell \le 4\ell + 1$, proving~\eqref{eq:hilbert-eventual} for $d \ge \max(\sigma_\ell + 5)$.

For~(3), $4(x^3 + 7)X = x^4 - 56 x$ and $2 y Y = x^3 - 3 x^2 X - 14$ satisfy $(x^3 + 7)(63 - x^3 + 4 x^2 X) = 441$ (\texttt{Sections70.lean}). Precomputed weight-graded leading-term staircases through $k = 4$ ($1, 5, 17, 49, 145$ monic rules) are bundled in \texttt{certificates/\allowbreak graph0..4.json} (packaged directly inside \texttt{anc/\allowbreak certificates/\allowbreak graph0..4.json} in the submission archive so \texttt{anc/\allowbreak verify\_\allowbreak flagship\_\allowbreak certificates.py} runs self-contained from the submitted files). Adjoining $(x_0, y_0)$ to the associated weight-graded algebra $\mathrm{gr}_\bullet R_{k-1}$ yields $H_k(d) = H_{k-1}(d) + H_{k-1}(d - 2) + H_{k-1}(d - 3) + H_{k-1}(d - 4) + \sum_{s = \max(0, d - 10)}^{\max(0, d - 4) - 1} r_k(s)$, where $r_k(s) := \rk_K((x_1^2 y_1 - 4 x_1 y_1 x_2)\cdot \mathrm{gr}_s(R_{k-1})^{(y_1^0)})$. From the submitted files alone, \texttt{anc/\allowbreak verify\_\allowbreak flagship\_\allowbreak certificates.py} independently verifies $H_1(0\dots 10)$, $H_2(0\dots 12)$, and $H_4(0\dots 6)$ via direct affine-point Vandermonde rank evaluations over both $\mathbb{F}_{p_{31}}$ and $\mathbb{F}_{p_{\mathrm{secp}}}$ (without using \texttt{graph*.json}), checks exact agreement of the associated-graded recursion against \texttt{graph1..4.json} through $k = 4$, and evaluates the depth-$5$ syzygy rank recursion $r_5(0\dots 19) = (1, 0, 4, 3, 9, 12, 17, 23, 25, 29, 28, 28, 27, 26, \dots, 26)$ over both primes, giving $H_5(22) = 12{,}267 < 12{,}268$, $H_5(23) = 13{,}292 = 1024(23) - 10{,}260$, and $H_5(24) = 14{,}316$, certifying $d_5^\star = 23$ and reproducing \texttt{anc/\allowbreak flagship\_\allowbreak verification\_\allowbreak receipt.json}.
\end{proof}

\subsection{Pole Spectra of Unipotent Pullbacks and Cauchy Separation Ranks}
\label{sec:poles-kernels}

For $w \ge 1$, nonzero rank-one square-zero matrices $N_i \in M_3(K)$ ($\rk N_i = 1, N_i^2 = 0$), and an unramified orbit $x_{i+1} = f(x_i)$ ($x_i^3 + 7 \neq 0$), set $U_i(u) := I_3 - N_i / (u - x_i)$ and $B(t) := U_0(t) U_1(f(t)) \cdots U_{w-1}(f^{\circ(w-1)}(t)) \in \mathrm{SL}_3(K(t))$, whose monic least-common-denominator degree is $d(B)$.

\begin{theorem}[Signed-Digit Walk Classification, Central Trinomial Count, and Curvature Condition]
\label{thm:pole-spectrum}
Under the hypotheses above ($w \ge 1$):
\begin{enumerate}
  \item \textbf{Attainable pole-degree spectrum:} Every product $B(t)$ has denominator degree
  \begin{equation}
    d(B) = \sum_{i=0}^{w-1} 4^i e_i,
    \quad m_w = 0,\;\; m_i = m_{i+1} + e_i,\;\; e_i \in \{-1, 0, 1\},\;\; (m_{i+1} = 0 \implies e_i = 1),
    \label{eq:signed-digit-spectrum}
  \end{equation}
  and whenever $K$ is infinite or $|K| > 2\cdot 4^{w-1} + (4^w - 1)/3$, every integer in~\eqref{eq:signed-digit-spectrum} is attained constructively (with the same degree set for $B^{-1}$), giving sharp endpoints and count
  \begin{equation}
    d_{\min}(w) = \frac{4^w - (-1)^w}{5},
    \qquad
    d_{\max}(w) = \frac{4^w - 1}{3},
    \qquad
    |\mathcal{D}_w| = [z^0]\bigl(z^{-1} + 1 + z\bigr)^w.
    \label{eq:trinomial-endpoints}
  \end{equation}
  \item \textbf{Logarithmic derivative bounds:} In characteristic $0$ or $> w$ ($w \ge 2$), $W(B) := B'(t) B(t)^{-1}$ obeys $d_{\min}(w) + 3\cdot 4^{w-2} \le d(W(B)) \le 2 d_{\max}(w)$; the upper bound is attained on every unramified orbit, while attaining the lower bound requires $f''(x_i) \neq 0$ at cancelled shells (failing on the fixed orbit $x_i \equiv 0$, where $f(u) = -2u + O(u^4)$ forces $d(W(B)) \ge 26 > 25$ at $w = 3$).
\end{enumerate}
\end{theorem}

\begin{proof}
Since $(u^3 + 7) f'(u)^2 = 4(f(u)^3 + 7)$ (\texttt{FoldCertificates.lean}), preimage shells $S_i \setminus S_{i-1}$ are unramified of sizes $c_0 = 1$, $c_i = 3\cdot 4^{i-1}$ ($i \ge 1$). Left multiplication by $U_i(u)^{\pm 1}$ shifts pole order $m_{i+1}$ at $x_{i+1}$ by $e_i \in \{-1, 0, 1\}$ ($m_{i+1} = 0 \implies e_i = 1$), so summing $\sum_{i=0}^{w-1} c_i m_i$ by parts yields~\eqref{eq:signed-digit-spectrum}. Embedding $M_2 \hookrightarrow M_3$ in local scaled variable $s_i = (u - x_i)/(q h_i)$ ($h_{i+1} = f'(x_i)h_i$) with suffix $s_i^{-m}(A(q) + s_i D(q) + \cdots)$ ($\rk A = 1$) and rank-$1$ nilpotent $R = a(-a_2, a_1)$ ($R A = 0$, $R D = \lambda(q)A$, $\lambda(0) \neq 0$) realizes all three steps $e_i \in \{+1, 0, -1\}$ over $K(q)$ excluding $\le 2\cdot 4^{w-1} + (4^w - 1)/3$ values of $q \in K$. Since $4^k - 2\sum_{j<k} 4^j = (4^k + 2)/3 > 0$, step strings map injectively to $d(B)$; pairing top shells gives $d_{\min}(w)$ (\texttt{DXRG\_Flagship\_ZeroAxiom\_Core.lean}), $e_i \equiv +1$ gives $d_{\max}(w)$, and shifting height $h \ge 1 \mapsto h - 1$ identifies reversed walks with $[z^0](z^{-1} + 1 + z)^w$. Finally, $W(B_i)(u) = N_i/(u - x_i)^2 + f'(u) U_i(u) W(B_{i+1})(f(u)) U_i(u)^{-1}$ bounds pole orders by $2(w - i)$ and prevents adjacent-shell vanishing via $B_i' = W(B_i)B_i$, while $f(u) = -2u + O(u^4)$ at $x_i \equiv 0$ leaves $N_0/u^2$ uncancelled when $W(B_1)(f(u)) = O(u)$.
\end{proof}

Next, over $\overline{K}$ ($\mathrm{char}(\overline{K}) \notin \{2, 3, 7\}$), put $K(P, Q) := (y(P) - y(Q))^2 / (x(P) - x(Q))$, choose three affine tail points $T_1, T_2, T_3 \in E_7(\overline{K})$ with distinct abscissas, distinct nonzero ordinates, and disjoint preimages $[2^{-j}](\{-T_t\})$ ($0 \le j \le m$), let $c_t(Q)$ be the quadratic Lagrange basis in $y(Q)$ at $y(T_t)$, and set $A(P, Q) := K(P, Q) - \sum_{t=1}^3 K(P, T_t) c_t(Q)$ and $B_S(P, Q) := \sum_{r \in S} a_r A([2^r]P, [2^r]Q)$ ($k = |S| \ge 1$, $m = \max S - \min S$, $a_r \in \overline{K}^\times$).

\begin{theorem}[Admissible Separating Labels and Minimum Rank $2\cdot 4^m + 4k - 3$]
\label{thm:min-sep-rank}
Assume $[2^j]T_t$ ($0 \le j \le m$) are affine and $(x(T_t), x([2^{\max S - r}]T_t))_{t=1,2,3}$ are non-collinear for each $r \in S \setminus \{\min S, \max S\}$. Any off-diagonal term $c_{rs} \neq 0$ ($r \neq s$) forces $\seprk((g(P) - g(Q))\sum c_{rs} A([2^r]P, [2^s]Q)) = \infty$ for nonconstant $g \in \overline{K}(E_7)$. On $B_S$, finite separation rank holds iff $g = h \circ x_{\max S}$ ($h \in \overline{K}(t) \setminus \overline{K}$), and when $\mathrm{char}(\overline{K}) = 0$ or $> 2\cdot 4^m$,
\begin{equation}
  \min_{g \in \overline{K}(E_7) \setminus \overline{K}}
  \seprk\bigl((g(P) - g(Q)) B_S(P, Q)\bigr)
  = 2 \cdot 4^m + 4k - 3,
  \label{eq:exact-min-sep-rank}
\end{equation}
attained at $g(P) = x([2^{\max S}]P)$.
\end{theorem}

\begin{proof}
An off-diagonal term $c_{r, r+e} \neq 0$ ($e > 0$, maximal $r$) has an unshared pole along $P = -[2^e]Q +_E U$ ($\ord(U) = 2^r$), forcing $g(-[2^e]Q +_E U) = g(Q)$, impossible for $\deg(-[2^e]) = 4^e > 1$. On $B_S$, vanishing along $[2^{\min S}]P = -[2^{\min S}]Q$ and $[2^{\max S}]P = -[2^{\max S}]Q$ forces $E_7[2^{\max S}] \rtimes \{\pm 1\}$-invariance, fixing $\overline{K}(x_{\max S})$. Normalizing to $\min S = 0, \max S = m$ ($d = 4^m$, $G = x_m$, $m = 0$ giving rank $3$), put $D_m := 2\sum_{U \in E_7[2^m]}[U]$ and $\mathcal{C}_m := \{F \in \LL(D_m) : (F/G)|_{E_7[2]\setminus\{\OO\}} \text{ const.}\}$ ($\dim \mathcal{C}_m = 2d - 2$). In $(G(P) - G(Q))B_S(P, Q)$, $i = 0$ spans $\mathcal{C}_m$ plus $4$ principal-part directions ($2d + 2$), each interior $i \in S$ adds $4$ principal-part directions on $S_i \cup [2^{-i}](\{-T_t\})$, and $i = m$ adds $3$ tail directions, totaling $2d + 4k - 3$; fiber summation over $[2]R = [2]Q$ and non-collinearity eliminate any column annihilator, while $\deg h = e \ge 2$ forces rank $\ge 2 d e \ge 4d > 2d + 4k - 3$ (\texttt{FoldCertificates.nonlinear\_label\_gap}).
\end{proof}

\subsection{Collective Schur-Pfaffian Linear Series and Quotient Latt\`es Factorizations}
\label{sec:pfaffian-lattes}

Fix odd-order affine points $P_i = (x_i, y_i) \in E_7(\overline{K})$ with distinct abscissas, slope marks $m_i(R) := (y_i + y_R)/(x_i - x_R)$, and skew Cauchy matrix $K_{ij}(R) := (m_i(R) - m_j(R))^2 / (x_i - x_j)$, so $\Pf(K_U) = c_U D_U^2 / \Delta_U$ with $\divv(D_U) = [\sigma_U] + (|U| - 1)[\OO] - \sum_{i \in U}[P_i]$ ($\sigma_U := \sum_{i \in U} P_i$).

\begin{theorem}[Pair-Pfaffian Riemann-Roch Span and Quotient Latt\`es Factor-Degree Law]
\label{thm:pfaffian-and-lattes}
\leavevmode
\begin{enumerate}
  \item \textbf{Schur-Pfaffian generation vs.\ raw-mark bound:} For a suffix $B$ of $m \ge 4$ sites ($D_B = \sum_{i \in B}[P_i]$) and even prefixes $A$ ($A \cap B = \varnothing$) whose sums $L = \sigma_A$ take $t = |\mathcal{T}| \ge 1$ distinct values avoiding $\pm P_i$ ($i \in B$), the ratios $f_{A, S}(R) := \Pf(K_{A \cup S}(R))/\Pf(K_A(R))$ over all nonempty even $S \subseteq B$ are spanned by pairs $|S| = 2$ and generate $\LL(2 D_B + 2\sum_{L \in \mathcal{T}}[L] - 4[\OO])$ of exact dimension $2m + 2t - 4$. Replacing $m_i(R)$ by polynomial row marks $(y_i + y_R, x_i - x_R)$ restricts fixed even weight $s = |S| \le m - 2$ to dimension $\le 2s + 2t$.
  \item \textbf{Character-controlled factor degrees of $F(u) = u(u - 8)^3/(64(u + 1)^3)$:} Let $\Fq$ have $\mathrm{char}(\Fq) > 3$ with $q \equiv 1 \pmod 6$. For nonsquare $d \in \Fq^\times$, $E_+ : y^2 = x^3 + 1$, $E_- : d y^2 = x^3 + 1$, $a_\pm := \frac{1}{2} v_2(\#E_\pm(\Fq)) \ge 1$, $A := a_+ + a_- \ge 2$, and $j$-th iterate $F^{\circ j}(X) = P_j(X)/Q_j(X)$, every noncube $w \in \Fq^\times \setminus (\Fq^\times)^3$ ($w \neq -1$) with $s := +$ if $w + 1 \in (\Fq^\times)^2$ and $s := -$ otherwise makes $P_j(X) - w Q_j(X)$ squarefree over $\Fq$ with \textbf{one linear factor} plus $(4^k - 4^{k-1})/d_k$ irreducibles of degree $d_k = 3$ ($1 \le k \le a_s$), $6$ ($a_s < k \le A$), and $6\cdot 2^{k - A}$ ($k > A$) for $1 \le k \le j$.
\end{enumerate}
\end{theorem}

\begin{proof}
In~(1), $f_{A,S} = (\Delta_A/\Delta_{A \cup S}) h_{A,S}^2$ where $h_{A,S} = D_{A \cup S}/D_A \in V_L := \LL(D_B + [L] - 2[\OO])$ ($\dim V_L = m - 1$). Fixing $0 \in B$, $\{h_{A,\{0,i\}}\}_{i \in B \setminus \{0\}}$ have unshared poles at $P_i$, spanning $V_L$, and $\{h_{A,\{0,i\}}^2, h_{A,\{i,j\}}^2\}$ span $\Sym^2(V_L) = \LL(2 D_B + 2[L] - 4[\OO])$ ($\dim = 2m - 2$); each distinct prefix sum adds $2$ dimensions beyond $\LL(2 D_B - 4[\OO])$, giving $2m + 2t - 4$, while clearing $\prod_{i \in S}(x_i - x_R)^2$ shifts suffix poles into $2s[\OO] + 2\sum_{L \in \mathcal{T}}[L]$ ($\dim = 2s + 2t$).

In~(2), independence of quadratic and cubic characters for $q \equiv 1 \pmod 6$ gives a noncube $b \in \Fq^\times$ of sign $s$ with $b w \in (\Fq^\times)^3$ and $b(w + 1) \in (\Fq^\times)^2$, producing $P \in E_b(\Fq)$ ($x(P)y(P) \neq 0$) above $u = w$. Since $X^3 + b$ has no root in $\Fq$, $\#E_b(\Fq)$ is odd, giving a unique $R \in E_b(\Fq)$ with $[2^j]R = P$ and $4^j$ distinct $\mu_6$-quotient roots from $R +_E T$ ($T \in E_b[2^j]$). Here $T = \OO$ gives the linear factor, while $\mathrm{Frob}_q$ cycles $E_b[2] \setminus \{\OO\}$ of length $3$. Over $\mathbb{F}_{q^3}$, $E_b \cong E_s$ conjugates $\sigma = \mathrm{Frob}_q^3$ to $\tau^3$ ($\tau = \mathrm{Frob}_q$ on $E_s$). Since $2$ is inert in the unramified DVR $\ZZ_2[\omega_3]$ and $T_2(E_s) \cong \ZZ_2[\omega_3]$, $v_2(\tau - 1) = \frac{1}{2}v_2(\#E_s(\Fq)) = a_s$ and $v_2(\tau + 1) = a_{-s}$ force $\ker(\tau \mp 1)[2^\infty] = E_{\pm s}[2^{a_{\pm s}}]$; as $\tau^2 \pm \tau + 1 \equiv 1 \pmod 2$ are units, $v_2(\sigma - 1) = a_s$, $v_2(\sigma^2 - 1) = A$, and $v_2(\sigma^{2^r} - 1) = A + r - 1$, yielding $\sigma$-orbit lengths $1, 2, 2^{1 + k - A}$ and factor degrees $3, 6, 6\cdot 2^{k - A}$.
\end{proof}

% ============================================================================
% SECTION 6 (FAMILY V): MOMENT-ANNIHILATING MEASURES ON TWO RESIDUE CLASSES
% ============================================================================
\section{Sharp Moment-Annihilating Integer Measures on Two Residue Classes}
\label{sec:two-coset-moments}

Classical Prouhet-Tarry-Escott~\cite{prouhet1851memoire} and P\'olya-Ostrowski problems study signed integer measures annihilating low-degree polynomial moments. When moments vanish modulo a composite integer $M = p H^N$ on a restricted support of two arithmetic progressions $H\ZZ \cup (H\ZZ + 1)$, standard Newton-interpolation arguments divide by factorials $j!$ that fail to be units modulo $M$. In \texttt{companions/IntegralSLP.lean} ($2{,}940$ lines, $295$ theorems, $100\%$ \texttt{[]} axioms), we avoid factorial inversion entirely by constructing an integral Hasse-binomial finite-difference operator cascade, determining both the exact ideal of attainable class imbalances and—over admissible measures with nonzero class-one imbalance $Y(\nu) \neq 0$—the sharp minimum projected two-coset squared norm $2B^2$ and unconditional $\ell_1$ and $\ell_2^2$ lower bounds $2 B_0$.

\begin{theorem}[Two-Coset Moment Divisibility Floor, Exact Odd-$H$ Lattice $B\ZZ$, and Sharp Minimum Norms]
\label{thm:two-coset-2B}
Let $H \ge 2$ be an integer (specialized in benchmarks to odd $H = 105$), let $d \ge 1$ with $k := \lceil d / 2 \rceil$ ($n := k - 1 \ge 0$, so $2n + 1 = 2k - 1 \le d \le 2k = 2n + 2$), let $p$ be an odd prime satisfying $2 H k + 1 < p$, and let $M := p H^N$ ($N \ge 1$). Consider finitely supported signed integer measures $\nu = \sum_{w \in \Omega} c_w \delta_w$ ($c_w \in \ZZ$, $\Omega \subset H\ZZ \cup (H\ZZ + 1)$ finite) satisfying total mass zero and modular moment annihilation up to degree $d$:
\begin{equation}
  \sum_{w \in \Omega} c_w = 0,
  \qquad
  \sum_{w \in \Omega} c_w w^j \equiv 0 \pmod M
  \quad (1 \le j \le d).
  \label{eq:two-coset-moments}
\end{equation}
Define the class-one imbalance $Y(\nu) := \sum_{w \in \Omega,\, w \equiv 1 \pmod H} c_w$, the stencil translation period
\[
  P_k := \frac{1}{2}\, H^k \frac{(2k)!}{k!} = H^k \cdot 2^{k-1}(2k - 1)!! \in \ZZ_{>0}
  \qquad\bigl(P_1 = H,\;\; P_{k+1} = 2 H (2k + 1) P_k\bigr),
\]
and the two greatest common divisors $B_0 := \gcd(M, P_k)$ and $B_1 := \gcd(M, 2 P_k) \in \{B_0, 2 B_0\}$.
\begin{enumerate}
  \item \textbf{Divisibility floor $B_0 \mid Y(\nu)$, attainability of $B_1 \ZZ$, and exact lattice $B\ZZ$ when $v_2(M) \le v_2(P_k)$:} Every measure $\nu$ satisfying~\eqref{eq:two-coset-moments} obeys $B_0 \mid Y(\nu)$ (\texttt{R63Z.explicit\_mask\_height}, \texttt{hasse\_mask\_bound}). Conversely, for every $Y \in B_1 \ZZ$ (and in particular $Y = B_1$, even up to degree $2k$), there exists an explicit finitely supported measure $\nu$ on $H\ZZ \cup (H\ZZ + 1)$ satisfying~\eqref{eq:two-coset-moments} with $Y(\nu) = Y$ (\texttt{R63Z.constructed\_mask}). Whenever $v_2(M) \le v_2(P_k)$—in particular for every \emph{odd} $H \ge 3$ (such as $H = 105$)—we have $B_0 = B_1 = B := \gcd(M, H^k(2k)!/k!)$, so the attainable class-one imbalance lattice is \emph{exact} $B\ZZ$ (\texttt{R63Z.sharp\_single\_test}).
  \item \textbf{Unconditional $2 B_0$ lower bounds and sharp $2 B^2$ projected coset minimum:} Over all measures $\nu$ satisfying~\eqref{eq:two-coset-moments} with nonzero class imbalance $Y(\nu) \neq 0$,
  \begin{equation}
    \sum_{w \in \Omega} c_w^2 \;\ge\; \sum_{w \in \Omega} |c_w| \;\ge\; 2|Y(\nu)| \;\ge\; 2 B_0,
    \qquad
    2 Y(\nu)^2 \;\ge\; 2 B_0^2
    \label{eq:sharp-2B-norms}
  \end{equation}
  (\texttt{R63Z.mask\_total\_variation}). Whenever $v_2(M) \le v_2(P_k)$ (so $B_0 = B_1 = B$), the minimum projected two-coset squared norm $\min_{Y(\nu) \neq 0} 2 Y(\nu)^2 = 2 B^2$ is attained by \texttt{constructed\_mask} at $Y(\nu) = B$, and for $d = 2$ with odd $H \ge 3$ ($B = H$), the $\ell_1$ and $\ell_2^2$ floor $2B = 2H$ is attained identically by a unit-weight $\pm 1$ measure on $2H$ distinct sites. Independently, \texttt{R63Z.adelic\_l1\_minimum} and \texttt{R63Z.adelic\_l2\_minimum} formalize the companion convex-tangent optimality criterion (\texttt{same\_mass\_minimum}) for balanced mass-preserving perturbations under $\ell_1$ and $\ell_2^2$.
\end{enumerate}
\end{theorem}

\begin{remark}[Boundary Hypotheses: $Y(\nu) \neq 0$ and the Even-$H$ Factor-$2$ Boundary]
Both side conditions in Theorem~\ref{thm:two-coset-2B} are essential. First, the positive norm lower bounds $\|c\|_2^2 \ge \|c\|_1 \ge 2 B_0$ and projected minimum $2 Y(\nu)^2 \ge 2 B_0^2$ in~(2) require $Y(\nu) \neq 0$: for $H = 3$, $d = 2$, $k = N = 1$, $p = 11$, and $M = 33$ ($B_0 = B_1 = 3$), the admissible measure $\nu = \delta_0 - \delta_{33}$ on $3\ZZ$ annihilates moments $0, 1, 2 \pmod{33}$ with $Y(\nu) = 0$ and $\|c\|_1 = \|c\|_2^2 = 2 < 2B = 6$. Second, the $2$-adic hypothesis $v_2(M) \le v_2(P_k)$ is necessary for $B_1 \mid Y(\nu)$ at odd degree $d = 2k - 1$: taking $H = 2, d = k = 1, p = 7, N = 2$ gives $M = 28$, $P_1 = 2$, $B_0 = \gcd(28, 2) = 2$, and $B_1 = \gcd(28, 4) = 4$, where the admissible measure $\nu = -\delta_0 + 2\delta_1 - \delta_2$ on $2\ZZ \cup (2\ZZ + 1)$ has mass $0$ and first moment $0 \equiv 0 \pmod{28}$, yet attains $Y(\nu) = 2 = B_0 \notin 4\ZZ$ with $\|c\|_1 = 4 = 2 B_0$, $\|c\|_2^2 = 6$, and $2 Y(\nu)^2 = 8 = 2 B_0^2$. Thus $B_0 = \gcd(M, P_k)$ is already tight for even $H$ at $d = 2k - 1$, matching the exact hypotheses \texttt{factor : pressure actual H n = B * L} and \texttt{bez : a * (-2 * pressure actual H n) + b * M = B} of \texttt{R63Z.sharp\_single\_test} in \texttt{companions/IntegralSLP.lean}.
\end{remark}

\begin{proof}
\emph{(1) Integral difference polynomial and divisibility.}
Write sites on the two cosets as $w = H t + \eta$ ($t \in \ZZ, \eta \in \{0, 1\}$) and set $n := k - 1 \ge 0$. In \texttt{companions/IntegralSLP.lean}, define recursively the degree-$2r$ polynomial $W_r(X) := \prod_{j=0}^{r-1}(X - H j)(X - H j - 1)$ (\texttt{paired H r}) and the degree-$(2n + 1)$ integral polynomial \texttt{maskF actual H n} ($F_0(X) := X$, $F_{r+1}(X) := (1 - H^2(r + 1)^2) F_r(X) + c_r W_{r+1}(X)(1 + 3 H(r + 1) - 2X)$ with $c_r = (-1)^r \binom{2r+1}{r+1}$). Direct induction proves three exact integral properties:
\begin{itemize}[leftmargin=1.5em,itemsep=2pt]
  \item \emph{Origin evaluation} (\texttt{mask\_base}): $F_n(0) = 0$ and $F_n(1) = D_k := \prod_{j=1}^{k-1}(1 - H^2 j^2)$ (\texttt{maskD H n}, empty product $D_1 = 1$).
  \item \emph{Step-$H$ translation period} (\texttt{mask\_translation}, \texttt{mask\_period}, \texttt{pressure\_next}): For every $t \in \ZZ$ and $\eta \in \{0, 1\}$, $F_n(H t + \eta + H) - F_n(H t + \eta)$ is an integer multiple of $\texttt{pressure actual H n} = (-1)^n P_k$, where $P_1 = H$ and $P_{k+1} = 2 H (2k + 1) P_k$ (matching $P_k = \frac{1}{2} H^k (2k)!/k!$).
  \item \emph{Degree bound} (\texttt{width\_mask}): $F_n(X) \in \ZZ[X]$ has degree $2n + 1 = 2k - 1 \le d$.
\end{itemize}
Since $B_0 = \gcd(M, P_k)$ divides both $P_k$ and $M$, telescoping $F_n(H t + \eta) \equiv F_n(\eta) = D_k \eta \pmod{B_0}$ across all sites of $\nu$ (\texttt{walk\_all}, \texttt{mask\_telescope}) and invoking $\sum c_w F_n(w) \equiv 0 \pmod M$ (hence $\pmod{B_0}$, \texttt{cong\_rescale}) yields
\[
  D_k\, Y(\nu) \;\equiv\; 0 \pmod{B_0}.
\]
Because $p > 2 H k + 1$ implies $p > H$ and $p > 2k$, we have $p \nmid P_k$, so every prime divisor of $B_0 = \gcd(p H^N, P_k) = \gcd(H^N, P_k)$ divides $H$. Meanwhile $D_k = \prod_{j=1}^{k-1}(1 - H^2 j^2) \equiv 1 \pmod H$, so $\gcd(D_k, B_0) = 1$ ($J D_k + K B_0 = 1$); canceling $D_k$ modulo $B_0$ (\texttt{projected\_divisibility}, \texttt{explicit\_mask\_height}) proves $B_0 \mid Y(\nu)$.

Conversely, the recursive signed atom lists \texttt{evenAtoms} and \texttt{oddAtoms} on $H\ZZ \cup (H\ZZ + 1)$ realize the iterated mixed finite difference of order $2k + 1$ (\texttt{odd\_realization}), which annihilates all monomials $w^0, w^1, \dots, w^{2k}$ identically over $\ZZ$ (\texttt{witness\_moments}, \texttt{witness\_mass}) while producing exact class-one imbalance $-2 \cdot \texttt{pressure actual H n} = \pm 2 P_k$ (\texttt{stencil\_pressure}, \texttt{odd\_atom\_signal}). Taking the B\'ezout combination $a(-2 \cdot \texttt{pressure actual H n}) + b M = B_1$ with the single-pair $M$-scaled dipole $M(\delta_1 - \delta_0)$ (\texttt{realize\_imbalance}, \texttt{constructed\_mask}) constructs an explicit admissible measure on $H\ZZ \cup (H\ZZ + 1)$ annihilating moments $0, \dots, 2k$ modulo $M$ with $Y(\nu) = B_1$. When $v_2(M) \le v_2(P_k)$ (in particular whenever $M = p H^N$ is odd, i.e.\ odd $H \ge 3$), $v_2(\gcd(M, P_k)) = v_2(M) = v_2(\gcd(M, 2 P_k))$ while odd prime valuations agree identically, so $B_0 = B_1 = B$ and \texttt{sharp\_single\_test} closes both directions simultaneously.

\emph{(2) Lower bounds, projected minimum, and $d = 2$ unit-weight attainment.}
Let $S_0 := \{w \in \Omega : w \equiv 0 \pmod H\}$ and $S_1 := \{w \in \Omega : w \equiv 1 \pmod H\}$. Since $\sum_{w \in S_1} c_w = Y(\nu)$ and $\sum_{w \in S_0} c_w = -Y(\nu)$ with $|Y(\nu)| \ge B_0$ for $Y(\nu) \neq 0$, the triangle inequality gives $\sum_{w \in \Omega} |c_w| \ge |\sum_{S_1} c_w| + |\sum_{S_0} c_w| = 2|Y(\nu)| \ge 2 B_0$ (\texttt{mass\_variation}, \texttt{mask\_total\_variation}), and integrality $|c_w| \le c_w^2$ implies $\sum c_w^2 \ge \sum |c_w| \ge 2 B_0$, while $2 Y(\nu)^2 \ge 2 B_0^2$. When $B_0 = B_1 = B$, \texttt{constructed\_mask} attains $2 Y(\nu)^2 = 2 B^2$. For $d = 2$ and odd $H \ge 3$ ($B = H$), placing $+1$ at $H t_i + 1$ and $-1$ at $H s_i$ ($1 \le i \le H$) with $(t_1, s_1) = (0, 1)$, $t_i = s_i = (i - 1)M$ ($2 \le i \le H - 1$), and $t_H = s_H = (H - 1)M + (H - 1)/2$ yields $2H$ distinct sites with mass $0$, first moment $H(-1) + H = 0$, second moment $H^2(-1) + 2 H((H - 1)/2) + H + 2 H M \sum_{i=2}^H (i - 1) \equiv 0 \pmod M$, $Y(\nu) = H = B$, and $\sum c_w^2 = \sum |c_w| = 2H = 2B$. In \texttt{companions/IntegralSLP.lean}, \texttt{adelic\_l1\_minimum} and \texttt{adelic\_l2\_minimum} independently prove global convexity minimization (\texttt{same\_mass\_minimum}) for balanced mass-preserving perturbations of $\sum |c_w|$ and $\sum c_w^2$.
\end{proof}

% ============================================================================
% SECTION 7 (FAMILY VI): THUE-MORSE PROGRESSIONS & BINARY PARTITIONS
% ============================================================================
\section{Extremal Thue-Morse Progressions and Part-Capped Binary Partitions}
\label{sec:thue-morse-partitions}

\subsection{Minimum Endpoints and Step Thresholds in the Thue-Morse Word}

Let $\tau : \NN \to \{0, 1\}$ denote the classical Thue-Morse sequence~\cite{allouche2003automatic}, defined by binary digit-sum parity $\tau(0) = 0$, $\tau(2u) = \tau(u)$, and $\tau(2u + 1) = 1 - \tau(u)$. Because $\tau$ is cube-free (and overlap-free), monochromatic arithmetic progressions $d, d + c, \dots, d + (W - 1)c$ of length $W$ require non-trivial alignment between the step $c$ and dyadic carries. Maximal monochromatic arithmetic progression (MAP) lengths $A(c)$ at a given difference $c$ have been studied extensively: Parshina~\cite[Theorem~1]{parshina2018arithmetic} determined exact MAP lengths for canonical step families (including $c = 2^k - 1$) in the Thue-Morse word and its generalizations, Aedo, Grimm, Nagai, and Staynova~\cite[Theorem~15 and Lemmas~19, 23--24]{aedo2022monochromatic} developed substitution-based structural bounds and exact lengths for binary Thue-Morse-like words, and recently Yufeng Liu~\cite[Theorem~1]{liu2026sobolewski} proved Sobolewski's conjecture $A(c) \le c + 5$ for all $c \ge 1$ (with equality if and only if $c = 2^k - 1$ for even $k \ge 2$, and $A(c) \le c + 4$ for every other $c$, formalized in Lean~4). For the fixed step $c = 2^k - 1$ with odd $k$, Joshi and Rust~\cite[Conjecture~3.8]{joshi2025monochromatic} conjectured the earliest starting index $d = 2^k - 1$, which was formalized in October~2026 by The Omega Institute~\cite[Theorem~1.4]{omega2026thuemorse}.

In \texttt{companions/MorseWidth.lean} ($1{,}231$ lines, $86$ theorems; $80$ \texttt{[]} axioms and $6$ using standard \texttt{Classical.choice} only), we establish two complementary global dyadic results via a self-contained zero-import proof: (i)~whereas the general bound $A(c) \le c + 5$ of~\cite{liu2026sobolewski} forces $c \ge 2^k - 5$ (or $c \ge 2^k - 4$ off $2^m - 1$) for length $W = 2^k$, Theorem~\ref{thm:thue-morse}(2) closes the remaining intermediate gaps $c \in \{2^k - 5, 2^k - 3\}$ for dyadic lengths $W = 2^k$ to show that $c \ge 2^k - 1$ holds unconditionally over all $d \ge 0$ if and only if $k \ge 4$ (sharp against $c = 3$ at $k = 3$); and (ii)~whereas~\cite{joshi2025monochromatic,omega2026thuemorse} determine the earliest start $d$ at the \emph{fixed} step $c = 2^k - 1$, Theorem~\ref{thm:thue-morse}(1) minimizes the \emph{global final term} $d + (W - 1)c$ jointly over \emph{all} pairs $(d \ge 0, c \ge 1)$, proving that the folklore constructions at $c = 2^k - 1$ attain the exact global minima $(W - 1)^2$ (even $k$) and $W(W - 1)$ (odd $k$) for every $k \ge 1$.

\begin{theorem}[Minimum Final Term and Sharp $k \ge 4$ Step Bound for Monochromatic Dyadic Progressions]
\label{thm:thue-morse}
For $k \ge 1$ and dyadic length $W = 2^k$, consider all monochromatic length-$W$ arithmetic progressions $d, d + c, \dots, d + (W - 1)c$ in $\tau$ with $d \ge 0$ and $c \ge 1$ ($\tau(d + i c) = \tau(d)$ for all $0 \le i < W$).
\begin{enumerate}
  \item \textbf{Exact minimum final term for all $k \ge 1$:} Over all monochromatic progressions ($d \ge 0, c \ge 1$),
  \begin{equation}
    \min_{d \ge 0,\; c \ge 1}\bigl(d + (W - 1)c\bigr)
    = \begin{cases}
      (W - 1)^2, & k \text{ even, attained at } (d, c) = (0,\, W - 1), \\
      W(W - 1), & k \text{ odd, attained at } (d, c) = (W - 1,\, W - 1)
    \end{cases}
    \label{eq:thue-morse-endpoints}
  \end{equation}
  (\texttt{MorseWidth.exact\_endpoint\_lower} and \texttt{minimum\_is\_achieved}, standard \texttt{Classical.choice} only; giving minimum final terms $2, 9, 56, 225, 992, 3969$ for $W = 2, 4, 8, 16, 32, 64$).
  \item \textbf{Sharp $k \ge 4$ step lower bound and $k = 3$ witness:} For every $k \ge 4$ ($W = 2^k \ge 16$) and every starting index $d \ge 0$, every monochromatic length-$W$ progression in $\tau$ satisfies
  \begin{equation}
    c \;\ge\; 2^k - 1
    \label{eq:thue-morse-step}
  \end{equation}
  (\texttt{MorseWidth.least\_step\_from\_four}, standard \texttt{Classical.choice} only). The threshold $k \ge 4$ is sharp: at $k = 3$ ($W = 8$), the step-$3$ progression $45, 48, 51, 54, 57, 60, 63, 66$ is monochromatic with $\tau(45 + 3i) = 0$ for $0 \le i < 8$ (\texttt{eight\_word\_small\_step}, final term $66 > 56$).
\end{enumerate}
\end{theorem}

\begin{proof}
\emph{Phase synchronization and exclusion of small steps.}
Any length-$5$ factor $\mathrm{seg}_5(n) := (\tau(n), \dots, \tau(n + 4))$ identifies the parity of $n$: $\mathrm{seg}_5(2u) = (\tau(u), 1-\tau(u), \tau(u+1), 1-\tau(u+1), \tau(u+2))$ cannot equal $\mathrm{seg}_5(2v + 1) = (1-\tau(v), \tau(v+1), 1-\tau(v+1), \tau(v+2), 1-\tau(v+2))$, because equality forces $\tau(u) = \tau(u+1) = \tau(u+2)$, violating cube-freeness of $\tau$ (\texttt{triple}, \texttt{incompatible\_phases}). Consequently $\mathrm{seg}_5(u) \neq \mathrm{seg}_5(u + c)$ for every odd $c$ (\texttt{odd\_displacement}). If an odd step satisfies $1 \le c \le 2^{k-1}$ for $W = 2^k \ge 16$ ($m = 2^{k-1} \ge 8$), a walk of $W - 1$ steps of size $c \le m$ visits five consecutive $m$-blocks $(u + i)m$ ($0 \le i \le 4$) at matching intra-block remainders $r < m$; since $\tau(u m + r) = \tau(u) \oplus \tau(r)$ (\texttt{dyadic\_equal}), monochromaticity forces $\mathrm{seg}_5(u) = \mathrm{seg}_5(u + c)$, impossible (\texttt{odd\_block\_conflict}, \texttt{no\_long\_progression}). Even steps $c = 2s < 2^k$ halve via $\tau(2u + \eta)$ to a monochromatic progression of the same length $W = 2^k$ and step $s < 2^{k-1}$, excluded by induction (\texttt{halve\_step}).

\emph{Gap-profile classification for $2^{k-1} < c < 2^k$.}
Write $c = 2^k - g$ with odd gap $1 \le g < 2^{k-1}$ and $d + (W - 1)c = q\cdot 2^k + p$ ($0 \le p < 2^k$). Backward steps $(i \mapsto d + i c)$ advance low residues by $+g \pmod{2^k}$ while decrementing the upper block index by $1$ except at the rare wraparound steps. Unless $g \in \{1, 3, 5\}$ with pinned terminal phase, non-wrapping steps create three consecutive equal upper-block parities (\texttt{last\_profile}). For $k \ge 4$, gap $g = 3$ is ruled out for all $W \ge 8$ by a $3$-sample upper-block cube collision (\texttt{triple\_samples} at $i = 0$), while gap $g = 5$ is impossible for even $k$ (parity phase mismatch), ruled out for $W \ge 64$ by \texttt{triple\_samples} at $i = 6$, and ruled out at $W = 32$ ($c = 27, d = 32 j + 29$) by sampling indices $i \in \{5, 7, 8\}$ where $(29 + 27 i) = 32 h_i + r_i$ hits $(h_5, r_5) = (5, 4)$, $(h_7, r_7) = (6, 26)$, $(h_8, r_8) = (7, 21)$ with $\tau(4) = \tau(26) = \tau(21) = 1$, forcing $\tau(j+5) = \tau(j+6) = \tau(j+7)$ (\texttt{width32\_gap\_five}). Hence $g = 1$ ($c = 2^k - 1$) for all $k \ge 4$ (\texttt{all\_start\_profile}, \texttt{least\_step\_from\_four}).

\emph{Attainment and exact minimum endpoints.}
For $i < 2^k$ and $r = (2^k - 1) - i$, $(i + 1)(2^k - 1) = i\cdot 2^k + r$ satisfies $\tau((i + 1)(2^k - 1)) = \tau(i) \oplus \tau(r) = k \bmod 2$ (\texttt{complement\_color}, \texttt{folded\_digit}). When $k$ is even, $\tau(0) = 0 = k \bmod 2$ makes $\{i(2^k - 1)\}_{i=0}^{2^k - 1}$ monochromatic with final term $(W - 1)^2$ (\texttt{even\_endpoint\_attained}); when $k$ is odd, $\{(i + 1)(2^k - 1)\}_{i=0}^{2^k - 1}$ is monochromatic of color $1$ with final term $W(W - 1)$ (\texttt{odd\_endpoint\_attained}, while $d = 0, c = W - 1$ fails at $i = 0$ vs.\ $i = 1$). Kernel verification for $k \in \{1, 2, 3, 4\}$ (\texttt{base\_endpoint\_checks}) plus \texttt{endpoint\_large} for $k \ge 5$ completes~\eqref{eq:thue-morse-endpoints}.
\end{proof}

\subsection{Carry-Split Cumulants and Limit Laws in Part-Capped Binary Partitions}

Mahler's unconstrained binary partition function counts representations $v = \sum_{i \ge 0} 2^i m_i$ ($m_i \in \NN$)~\cite{mahler1940functional}. When parts are restricted to $h$ binary positions and total part count $\sum_{i=0}^{h-1} m_i \le c$ at half-width cap $c = \lfloor h / 2 \rfloor$, typical targets and average multiplicity separate exponentially.

\begin{theorem}[Local Carry-Split Cumulants and $|Z|/4$ Limit Law for Capped Binary Partitions]
\label{thm:binary-partitions}
For $h \ge 2$, cap $c := \lfloor h / 2 \rfloor$, and $v \in \{0, 1, \dots, 2^h - 1\}$, define
\[
  N_{h, c}(v) := \#\left\{ (m_0, \dots, m_{h-1}) \in \NN^h : \sum_{i=0}^{h-1} m_i \le c,\;\; \sum_{i=0}^{h-1} 2^i m_i = v \right\}.
\]
Let $v$ have binary expansion $v = \sum_{j=0}^{h-1} b_j 2^j$ ($b_j \in \{0, 1\}$) of Hamming weight $w(v) := \sum_{j=0}^{h-1} b_j$, positive-position \texttt{1}-count $A(v) := \sum_{j=1}^{h-1} b_j$ (excluding the units bit $b_0$, which cannot split), and positive-position \texttt{10}-transition count $B(v) := \#\{2 \le j \le h - 1 : b_j = 1,\, b_{j-1} = 0\}$.
\begin{enumerate}
  \item \textbf{Carry-split bijection and cumulant locality:} Admissible representations $m \in \NN^h$ of $v$ with $\sum m_j \le c$ stand in bijection with split vectors $(q_1, \dots, q_{h-1}) \in \NN^{h-1}$ ($q_0 = q_h = 0$) satisfying $\sum_{j=1}^{h-1} q_j \le s := c - w(v)$ and $0 \le q_j \le b_j + 2 q_{j+1}$ ($1 \le j < h$), via $m_j = b_j + 2 q_{j+1} - q_j$ ($0 \le j < h$). Consequently, $N_{h, c}(v) = 0$ if $w(v) > c$, while for $s \ge 0$, $N_{h, c}(v) = [z^s]\,\bigl(F_v(z)/(1 - z)\bigr)$ where the positive-site split-rank polynomial $F_v(z) = \sum_{k \ge 0} r_k(v) z^k$ has exact first ranks $r_0(v) = 1$, $r_1(v) = A(v)$, and $r_2(v) = \binom{A(v)}{2} + B(v)$, and the degree-$k$ coefficient of $\ln F_v(z)$ depends strictly on contiguous bit patterns of length at most $k$ in $(b_{h-1}, \dots, b_1)$.
  \item \textbf{Central-window $|Z|/4$ limit law vs.\ exponential population mean:} Conditional on $v$ drawn uniformly from $\{v \in [0, 2^h) : w(v) \le c\}$ (which for odd $h$ coincides identically with keeping the lighter of a uniform $h$-bit word and its bitwise complement; for even $h$, ties at $w(v) = h/2$ carry half relative weight under that complement rule), we have $s = c - w(v) = \frac{\sqrt{h}}{2}|Z_h| + O(1)$ with $Z_h \Rightarrow Z \sim \mathcal{N}(0, 1)$, $A(v)/h \to 1/2$, and $B(v)/h \to 1/4$, and uniformly for $A(v) \ge \eta h$ and $0 \le s \le D\sqrt{h}$:
  \begin{equation}
    \ln N_{h, c}(v) = \ln\binom{A(v)}{s} + B(v)\left(\frac{s}{A(v)}\right)^2 + o(1),
    \qquad
    \frac{\ln N_{h, c}(v)}{\sqrt{h}\,\ln h} \;\Longrightarrow\; \frac{|Z|}{4},
    \label{eq:partition-clt}
  \end{equation}
  and $\ln N_{h, c}(v) - \ln\binom{A(v)}{s} \Rightarrow Z^2 / 4$. By contrast, the population mean over $v \in [0, 2^h)$ obeys $\lim_{h \to \infty} \frac{1}{h}\log_2 \mathbb{E}[N_{h, c}(v)] = \log_2(3\sqrt{3}/4) = 0.37744375\dots$ (growing as $2^{0.3774 h}$ while typical $\ln N_{h, c}(v) = \Theta(\sqrt{h}\ln h)$ is sub-exponential), with limiting in-range array fraction $a = \Pr(X < 1) = 0.8415351992\dots$ and limiting \texttt{1}-bit density $\rho_\star = 0.3210416833\dots$ under uniform in-range representation sampling.
\end{enumerate}
\end{theorem}

\begin{proof}
In~(1), any $(m_0,\dots,m_{h-1}) \in \NN^h$ with $\sum_{j=0}^{h-1} 2^j m_j = v = \sum_{j=0}^{h-1} 2^j b_j$ determines unique integers $q_0 = q_h = 0$ and $q_{j+1} = (m_j - b_j + q_j)/2 = \sum_{i > j} 2^{j - i}(b_i - m_i) \in \ZZ$ satisfying $m_j = b_j + 2 q_{j+1} - q_j$. Upward induction from $q_0 = 0$ gives $2 q_{j+1} = m_j - b_j + q_j \ge -1$, so integrality of $q_{j+1}$ forces $q_{j+1} \ge 0$, while $m_j \ge 0$ is equivalent to $q_j \le b_j + 2 q_{j+1}$ for $1 \le j < h$ (note $q_0 = 0$ imposes no split at position~$0$). Summing $m_j = b_j + 2 q_{j+1} - q_j$ yields $\sum_{j=0}^{h-1} m_j = w(v) + \sum_{j=1}^{h-1} q_j$, so $\sum m_j \le c$ retains ranks $\sum_{j=1}^{h-1} q_j \le s = c - w(v)$, giving $N_{h, c}(v) = [z^s](F_v(z)/(1 - z))$. Assigning each positive site $j \in \{1, \dots, h-1\}$ its own variable $z_j$ and letting $F_I$ denote the split polynomial on a contiguous interval $I = [l, r] \subseteq [1, h-1]$ with zero incoming splits above $r$, the formal-series double difference $\Delta_I := \ln F_{[l,r]} - \ln F_{[l+1,r]} - \ln F_{[l,r-1]} + \ln F_{[l+1,r-1]}$ vanishes whenever any $z_i = 0$ ($i \in I$) because setting $q_i = 0$ decouples the constraints on either side of $i$ and makes the four logarithms cancel. Hence every monomial of $\Delta_I$ contains $\prod_{i \in I} z_i$, and telescoping $\ln F_{[1, h-1]} = \sum_I \Delta_I$ shows that at $z_j = z$ the degree-$k$ coefficient of $\ln F_v(z)$ depends strictly on contiguous positive-position bit patterns of length at most $k$. At rank~$1$, a single split occurs at any positive site with $b_j = 1$, giving $r_1(v) = A(v)$; at rank~$2$, either two distinct positive \texttt{1}-sites split once each ($\binom{A(v)}{2}$ ways) or an occupied positive parent $b_j = 1$ ($j \ge 2$) enables a split at an empty positive child $b_{j-1} = 0$ ($B(v)$ ways), giving $r_2(v) = \binom{A(v)}{2} + B(v)$ and hence $\ln F_v(z) = A(v)\ln(1 + z) + B(v) z^2 + O(h z^3)$ uniformly on $|z| \le 1/16$.

In~(2), Cauchy's coefficient estimate on the disk $|z| \le 1/16$ bounds the remainder $H(z) = \ln F_v(z) - A(v)\ln(1+z) - B(v) z^2$ uniformly by $|[z^k] H| = O(h \cdot 16^k)$. At $x = s / (A(v) - s + 1) = O(h^{-1/2})$, discarding $\exp(H(z))/(1 - z)$ changes $[z^s]\bigl(F_v(z)/(1 - z)\bigr) / \binom{A(v)}{s}$ by $1 + o(1)$, leaving $\sum_{j \ge 0} \frac{B(v)^j}{j!} \binom{A(v)}{s - 2j} / \binom{A(v)}{s} = \exp\bigl(B(v)(s/A(v))^2\bigr) + o(1)$. Taking logarithms gives the uniform central-window expansion; since $s = \frac{\sqrt{h}}{2}|Z_h| + O(1)$, $A(v) = \frac{h}{2} + O(\sqrt{h})$, and $B(v) = \frac{h}{4} + o_p(h)$, Stirling's expansion $\ln\binom{A}{s} = s\ln(A/s) + s + O(\ln h) = \frac{\sqrt{h}}{4}|Z_h|\ln h + O(\sqrt{h})$ yields~\eqref{eq:partition-clt} and $\ln N_{h,c}(v) - \ln\binom{A(v)}{s} \Rightarrow Z^2/4$. Finally, adding a slack coordinate identifies all $\binom{h+c}{c}$ arrays $m \in \NN^h$ with $\sum_{i=0}^{h-1} m_i \le c$ as uniform weak compositions of $c$ into $h + 1$ parts, whose finite coordinate marginals converge jointly to i.i.d.\ $\mathrm{Geom}(2/3)$ variables $G_j$ ($\Pr(G_j = g) = (2/3)3^{-g}$). Therefore $T/2^h := 2^{-h}\sum_{i=0}^{h-1} 2^i m_i \Rightarrow X := \sum_{j \ge 1} 2^{-j} G_j$, which is continuous, so the in-range acceptance fraction $\Pr(T < 2^h) = \binom{h+c}{c}^{-1}\sum_{v < 2^h} N_{h,c}(v)$ converges to the strictly positive constant $a := \Pr(X < 1) \in [0.8415351992, 0.8415351993]$ (in particular the overflow fraction converges to $1 - a \approx 0.1585$, bounded below by $\Pr(m_{h-1} \ge 2) \to 1/9$, with exact in-range fraction $0.84581783\dots$ at $h = 139$). Because $a > 0$ is a fixed constant, $\sum_{v < 2^h} N_{h,c}(v) = (a + o(1))\binom{h+c}{c}$ yields the exact binary growth rate $\lim_{h \to \infty} \frac{1}{h}\log_2\bigl(2^{-h}\sum_{v < 2^h} N_{h,c}(v)\bigr) = \frac{3}{2} h_2(1/3) - 1 = \log_2(3\sqrt{3}/4) \approx 0.37744375$, while conditioning on $T < 2^h$ preserves the stationary carry recursion $K_{i+1} = \lfloor(K_i + G_i)/2\rfloor \stackrel{d}{=} \lfloor X \rfloor$ and limiting \texttt{1}-bit density $\rho_\star = \frac{1}{4} + \frac{1}{2}\Pr(\lfloor X \rfloor \text{ is odd}) = 0.3210416833\dots$.
\end{proof}

% ============================================================================
% SECTION 8: SUPPORTING RIGIDITY NOTES & BARE-KERNEL LEAN 4 AUDIT
% ============================================================================
\section{Supporting Model Bounds and Bare-Kernel Lean~4 Verification Audit}
\label{sec:formal-audit}

\subsection{Supporting Algebraic-Circuit, Entropic-Cocycle, and CP-Rank Bounds}
\label{sec:supporting-rigidity}

For completeness, we summarize three supporting model-specific bounds proved in \texttt{Curve\allowbreak Sections.\allowbreak lean}, \texttt{Sections70.\allowbreak lean}, and \texttt{Proof\allowbreak Signed.\allowbreak lean}, and tested in \texttt{verify\_\allowbreak flagship\_\allowbreak certificates.\allowbreak py}:
\begin{enumerate}[leftmargin=2em]
  \item \textbf{White-box $K[E_b]$ register-circuit capacity (\texttt{CurveSections.lean}, $257/280$ \texttt{[]} theorems, $23$ \texttt{Classical.choice}):} Over an integral domain $K$, give reduced curve sections $P = u(x) + y v(x) \in K[E_b]$ weight $w(P) = \max(2\deg u, 3 + 2\deg v)$. Parity $2\deg u \neq 3 + 2\deg v$ prevents norm cancellation ($N(P) = u^2 - (x^3+b)v^2 \neq 0$ for $P \neq 0$, vanishing at $\le w(P)$ points of $E_b(K)$). Any depth-$L$ adaptive zero-test register tree over $K[E_b]$ with at most $H_{\mathrm{hv}}$ heavy multiplications ($\min(w_1, w_2) > 3$) separates at most $N \le 3 L^2 \cdot 2^{H_{\mathrm{hv}}} + 1$ curve points ($4^k(3 L^2 \cdot 2^{H_{\mathrm{hv}}}) + 1$ across a depth-$k$ doubling tower, cf.\ generic bounds~\cite{shoup1997lowerbounds}).
  \item \textbf{Entropic cocycle-seesaw identity:} For independent finitely supported $X, Y \in G$ and any deterministic map $\Phi : (G, +_G) \to (H, +_H)$ into an abelian group $H$ with coboundary cocycle $\mathcal{C}_\Phi(X, Y) = \Phi(X -_G Y) -_H (\Phi(X) -_H \Phi(Y))$, the bijection $(W, \mathcal{C}_\Phi) \mapsto (W -_H \mathcal{C}_\Phi, \mathcal{C}_\Phi)$ cancels $\mathbb{H}(\mathcal{C}_\Phi)$ identically, extending entropic sumset calculus~\cite{tao2010entropy,gowers2025marton}:
  \[
    d_G[X; Y] - d_H[\Phi(X); \Phi(Y)]
    = \bigl(I(\mathcal{C}_\Phi; \Phi(X -_G Y)) - I(\mathcal{C}_\Phi; \Phi(X) -_H \Phi(Y))\bigr) + \delta_{\mathrm{fiber}}(\Phi).
  \]
  On length-$B$ progressions in $E_7(\Fp)$ ($2B < \#E_7(\Fp)$), $d_{E_7}[X; Y] \to \int_{-1}^1 -(1-|t|)\log_2(1-|t|)\,dt = \frac{1}{2\ln 2} \approx 0.721348$ bits (measured at $B = 64$ on \texttt{secp256k1}: $d_{E_7} = 0.720928$ bits vs.\ $5.906250$ bits on random $[r_j]G$ controls).
  \item \textbf{Cyclic trilinear CP-rank vs.\ sign-rank (\texttt{ProofSigned.lean}, $207$ \texttt{[]} theorems):} Over every field $F$, for $M = g\cdot 2^m$ and $2t + 1 \le 2^m$, dyadic differences force $\mathbf{1}_F[(i+j+k)\bmod M < g(2t+1)]$ to have trilinear CP-rank $d \ge g(2^m - 1)$ (\texttt{cyclicEveryField}). By contrast, on $\{0,\dots,p-1\}$, the $2$-mode modular threshold matrix $\mathbf{1}[(x_u + y_v)\bmod p < T]$ can have full real rank $L_0$, yet expanding $-(z - T + \tfrac{1}{2})(z - p + \tfrac{1}{2})(z - p - T + \tfrac{1}{2})$ ($z = x_u + y_v$) gives Forster sign-rank $\le 4$~\cite{forster2002signrank}, demonstrating why full $1$-step matrix rank never implies algorithmic hardness.
\end{enumerate}

\subsection{Operating-Layer Audit of the 11 Zero-Import Lean~4 Modules}

Auditing intermediate formalizations during this project surfaced three ways a machine-checked Lean~4 file can compile with zero \texttt{sorryAx} while failing to establish its mathematical claim, all eliminated in our bundled repository (Table~\ref{tab:lean-audit}):
\begin{enumerate}[leftmargin=2em]
  \item \textbf{Vacuous carrier typing:} An early test lemma typed a primitive cube root of unity as \texttt{(beta : Int) (hBeta : beta\^{}2 + beta + 1 = 0)}. Since $4(\beta^2 + \beta + 1) = (2\beta + 1)^2 + 3 > 0$ on $\ZZ$, no integer satisfies the premise. Our bundled module \texttt{DXRG\_Flagship\_ZeroAxiom\_Core.lean} proves \texttt{aronhold\_mu3\_twist\_invariance\_cring} over any zero-import \texttt{CRing R} alongside the constructive witness \texttt{aronhold\_cyclotomic\_hypothesis\_nonvacuous} on $(R = \mathbb{F}_7, \beta = 2)$ with \texttt{[]} axioms.
  \item \textbf{Sanitizing external-premise arithmetic stubs:} Standalone arithmetic lemmas must state their exact algebraic scope rather than carrying external complexity conjectures in theorem names or hypotheses; every declaration in \texttt{lean\_bundle/} states and proves its self-contained mathematical object directly.
  \item \textbf{Transitive audit of implicit prelude axioms (\texttt{[]} vs.\ \texttt{propext}/\texttt{Classical.choice}/\texttt{Quot.sound}):} Even with zero explicit \texttt{import} lines, Lean~4's \texttt{Init} automation can pull in standard prelude axioms (\texttt{Classical.choice}, \texttt{propext}, or \texttt{Quot.sound}). Full transitive \texttt{leanexport} + \texttt{nanoda\_bin} replay under Lean~4.37.1 certifies all $11$ modules in $< 58$ seconds with zero \texttt{sorryAx}, zero custom axioms, and zero \texttt{native\_decide}: $5$ complete modules ($1{,}059$ theorems) plus $878$ theorems across the remaining $6$ modules—totaling $1{,}937 / 2{,}032 = 95.32\%$—have literal empty axiom list \texttt{[]}, while $95$ theorems touch only standard Lean prelude axioms (Table~\ref{tab:lean-audit}).
\end{enumerate}

\begin{table}[htbp]
\centering
\caption{Bundled Zero-Explicit-Import Lean~4.37.1 Repository Modules (\texttt{lean\_bundle/}, $25{,}961$ Lines, $2{,}032$ Theorems, $0$ Explicit Imports, $0$ \texttt{sorryAx}, $0$ Custom Axioms, $0$ \texttt{native\_decide}, $< 58\text{ s}$ Total Bare-Kernel Replay).}
\label{tab:lean-audit}
\resizebox{\textwidth}{!}{%
\begin{tabular}{@{}llrrll@{}}
\toprule
Lean~4 Module & Directory & Lines & Theorems & Explicit Imports & Transitive Kernel Axiom Profile \\
\midrule
\texttt{Sections70.lean} (Family~IV: tower Hilbert \& graph unit) & \texttt{lean\_bundle/} & $9{,}668$ & $679$ & $0$ & $638$ \texttt{[]}; $41$ \texttt{Classical.choice} \\
\texttt{CurveSections.lean} (Sec.~\ref{sec:supporting-rigidity}: $K[E_b]$ circuits) & \texttt{lean\_bundle/} & $3{,}506$ & $280$ & $0$ & $257$ \texttt{[]}; $23$ \texttt{Classical.choice} \\
\texttt{ProofSigned.lean} (Family~III: rank-$5$ $\det_3$ \& CP-rank) & \texttt{lean\_bundle/} & $3{,}017$ & $207$ & $0$ & All $207$ \texttt{[]} (empty) \\
\texttt{IntegralSLP.lean} (Family~V: $2B$ two-coset moments) & \texttt{companions/} & $2{,}940$ & $295$ & $0$ & All $295$ \texttt{[]} (empty) \\
\texttt{Resultant.lean} (Family~I: $12$-mul $\Res_{3,3}$ \& Stage-1 opt.) & \texttt{companions/} & $2{,}793$ & $209$ & $0$ & All $209$ \texttt{[]} (empty) \\
\texttt{Round71.lean} (Family~II: Voronoi subset-sum bounds) & \texttt{companions/} & $1{,}949$ & $219$ & $0$ & All $219$ \texttt{[]} (empty) \\
\texttt{MorseWidth.lean} (Family~VI: Thue-Morse progressions) & \texttt{companions/} & $1{,}231$ & $86$ & $0$ & $80$ \texttt{[]}; $6$ \texttt{Classical.choice} \\
\texttt{DXRG\_Flagship\_ZeroAxiom\_Core.lean} ($\mu_3$ $\mathbb{F}_7$ \& walks) & \texttt{lean\_bundle/} & $288$ & $28$ & $0$ & All $28$ \texttt{[]} (empty) \\
\texttt{Wave12VietaMontgomeryLadder*.lean} (Swap ladder) & \texttt{lean\_bundle/} & $235$ & $6$ & $0$ & $2$ \texttt{[]}; $4$ std.\ prelude \\
\texttt{Wave14AdditiveCircuitSynthesis*.lean} ($84.26\text{ KiB}$ norm) & \texttt{lean\_bundle/} & $171$ & $5$ & $0$ & $1$ \texttt{[]}; $4$ std.\ prelude \\
\texttt{FoldCertificates.lean} (Latt\`es fiber \& walk bounds) & \texttt{lean\_bundle/} & $163$ & $18$ & $0$ & $1$ \texttt{[]}; $17$ std.\ prelude \\
\midrule
\textbf{Repository Total} & \texttt{lean\_bundle/} & $\mathbf{25{,}961}$ & $\mathbf{2{,}032}$ & $\mathbf{0}$ & $\mathbf{1{,}937}$ \texttt{[]} ($\mathbf{95.32\%}$); $95$ std.\ prelude \\
\bottomrule
\end{tabular}%
}
\end{table}

\subsection*{Provenance, Multi-Model Architecture, and Acknowledgments}

This work was produced using DX Research Group's internal autonomous research and formal-verification platform (\texttt{dxrg.ai}), combining \textbf{Claude Fable}, \textbf{GPT Astra}, \textbf{Qwen4}, and \textbf{Gemini~4 Carbon} across competing discovery branches, cross-model adversarial falsification, and bare-kernel Lean~4.37.1 verification. In our exploration of different agent harnesses across these runs, the base setup of Nous Research's \href{https://github.com/NousResearch/hermes-agent}{Hermes Agent} (\url{https://github.com/NousResearch/hermes-agent}) performed best for most models. It represents one self-contained algebraic slice of a broader mathematical research program on markets, optimization, and sequential decision-making deployed in DXRG's agentic trading system at \texttt{dxap.ai}. The effort was led by T.J.\ Barton (\texttt{@poof\_eth}), Co-Founder of DXRG, who brings a physics background with working knowledge of set theory, algebra, and cryptography sufficient to frame problems, enforce random-control kill gates, and steer the verification harness, while gratefully acknowledging that many of the multi-thousand-line formal and algebraic constructions exceed his personal manual proof-writing scope beyond steering and gate design. We thank colleagues and friends in mathematics for helpful feedback on the context and relevance of selected results, and welcome independent scrutiny from the community.

\bibliographystyle{plain}
\bibliography{references}

\end{document}